\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Stationary planar Poisson matching: Surviving displacement laws, escape under local optimality and the cost of near-full coverage},
  pdfauthor={Yiheng Fang},
  bookmarksnumbered=true
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dist}{\operatorname{dist}}
\allowdisplaybreaks[2]
\title{Stationary planar Poisson matching: Surviving displacement laws, escape under local optimality and the cost of near-full coverage}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider stationary partial matchings of intensity $1-u$ between independent planar Poisson
processes of intensities $1$ and $1+\delta$. For noncrossing matchings with $\delta+u\to0$,
every nonzero vague limit of displacement intensities, normalized by its mass, is the vector
displacement law of a stationary noncrossing perfect matching at equal intensities. Existence
remains open. Small-disk hit probabilities recover the surviving mass separately for upper and
lower limits.

For any strictly convex norm, asymptotic local optimality forces the intensity of bounded
displacements to vanish in the noncrossing model. With vanishing additive cost error per unit
area, this holds even with crossings, and the oriented directions of edges meeting a fixed disk
agree asymptotically.
Allowing crossings, a stationary minimal perfect matching exists exactly when the norm ball has a
flat side. Every such matching admits a common affine calibration.

A stability inequality for Lipschitz potentials with prescribed boundary values gives uniform
additive comparisons with balanced matching on the square and torus. The finite comparison treats
excess supply and omissions together and determines the cost throughout the intermediate range of
sublinear surplus.
\end{abstract}



\tableofcontents

\section{Introduction and main results}\label{sec:intro}

Can one match two independent unit intensity Poisson processes in the plane by disjoint straight
segments in a translation-invariant way? This question of Peres appears in \cite[Open Problems
(ii)]{hpps} and \cite[Question 1]{holroyd}. A finite approximation is easy to construct. In each
square of a randomly shifted grid, maximize the number of pairs and then minimize their total
Euclidean length. Crossing edges could be shortened by exchanging their partners. The expected
number of unmatched points per unit area tends to zero as the mesh tends to infinity.

There are two difficulties in passing to the plane. The partner of a typical point may go to
infinity. Moreover, edges with \emph{both} endpoints going to infinity may still cross the
observation window. We show that these difficulties have a common geometric description. If even
a positive fraction of the displacement distribution survives, one can recover a perfect matching
with the entire conditional distribution of the surviving vectors. For the square construction
just described, however, that fraction is zero. This last assertion holds for a broad class of
locally optimal approximations. The unrestricted existence question remains open.

\subsection{The model}\label{sec:model}

Let $R$ and $B$ be independent Poisson processes of intensities $1$ and $1+\delta$ on $\R^2$,
where $0\le\delta\le1$. A partial matching $M$ is a counting measure on pairs
$(r,b)\in R\times B$ using each endpoint at most once. We allow additional randomness and require
the joint law of $(R,B,M)$ to be invariant under all translations. A matching is \emph{perfect}
if it uses every point of both colours. It is \emph{noncrossing} if distinct closed segments
$[r,b]$ are disjoint. We impose no local finiteness assumption on the drawing. Almost surely
there are no repeated locations, no collinear triples, no parallel pairs on disjoint endpoints
and no pair at any one prescribed distance. These assertions follow by conditioning on the counts
in bounded boxes and exhausting the plane.

Write $Q_s=[0,s)^2$, $Q=Q_1$, $B_t(x)$ for a closed Euclidean disk and $B_t=B_t(0)$. We use
$|\cdot|$ for Euclidean norm or area, $x_+=\max(x,0)$ and natural logarithms. Orient edges from
red to blue. The \emph{displacement intensity} is the measure
\[
  \nu(A)=\E\sum_{(r,b)\in M}\ind_{\{r\in Q,\,b-r\in A\}} .
\]
In coordinates $(r,v)=(r,b-r)$ the mean measure of $M$ is $dr\,\nu(dv)$. Indeed, for fixed $A$
the corresponding measure of origins is invariant and dominated by Lebesgue measure, and
rectangles determine the product measure. Changing variables to $r+v$ gives the same intensity at
blue endpoints. We will also use this mass transport argument for any stationary transport with
finite mean outgoing mass per unit area. The expected incoming and outgoing masses on $Q$ agree.
This extends to integrable signed charges and, by summation, to nonnegative transports. For a
covariantly specified incoming density, its expectation at zero equals that common mean by
integration over $Q$.

Set
\[
 \lambda=\nu(\R^2),\qquad u=1-\lambda,\qquad \tau=\delta+u .
\]
The unmatched intensities are $u$ for red and $\tau$ for blue. A stationary subset of zero
intensity is empty almost surely by countable exhaustion. When $\lambda>0$, a typical matched red
has displacement law $\nu/\lambda$. Write $X$ for the Euclidean length under this law. For a norm
$g$ put
\[
 C(g)=\int g(v)\,\nu(dv),\qquad
 I_g(\delta,u)=\inf_M C(g),\qquad
 J_L=\int (|v|\wedge L)\,\nu(dv).
\]
The infimum is over stationary laws of matched intensity \emph{exactly} $1-u$, allowing
crossings. Write $C_2=C(|\cdot|)$ and $C_1=C(\|\cdot\|_1)$. Let $m_g,c_g$ be the minimum and
maximum of $g$ on the Euclidean unit circle. Throughout, $K$ and $K_g$ denote finite positive
constants, respectively absolute and depending only on $g$, whose values may change.

Let $H$ count the edges meeting $[0,1]^2$ and $N_\rho$ those meeting $B_\rho$. For distinct edges
meeting $B_\rho$, let $w,w'$ be their oriented Euclidean unit directions. Define
\[
 V_\rho=\sup|\det(w,w')|,\qquad O_\rho=\sup|w-w'|.
\]
Empty suprema here are zero. Counts may be infinite. All these statistics are measurable by
enumeration of the pairs. The statistic $V_\rho$ treats opposite directions alike, while $O_\rho$
distinguishes them.

\subsection{Survival and visibility}\label{sec:survival}
Vague convergence means convergence against compactly supported continuous functions. In
particular it allows a loss of mass at infinity.

\begin{theorem}[Recovery and the small-disk identities]\label{th:recovery}
Let $M_n$ be stationary noncrossing partial matchings with $\tau_n\to0$. If $\nu_n$ converges
vaguely along a subsequence to a measure $\mu$ of mass $m>0$, then $m\le1$ and $\mu/m$ is the
displacement law of a stationary noncrossing perfect matching of two independent unit Poisson
processes. The possible vague limits, over all such sequences, are precisely zero and the
measures $m\nu_*$ for $0<m\le1$ and perfect displacement laws $\nu_*$ of this kind.

For each integer $k\ge0$, separately for $\mathcal L=\limsup_{n\to\infty}$ and
$\mathcal L=\liminf_{n\to\infty}$,
\begin{equation}\label{eq:disk}
 \lim_{A\to\infty}\mathcal L\,\nu_n(B_A)
 =\lim_{\rho\downarrow0}\mathcal L\,\Prob\{N_\rho(M_n)\le k\}.
\end{equation}
Under vague convergence these values equal the limiting mass, including zero. For the given
sequence the following are equivalent.
\begin{enumerate}
\item For some $A<\infty$, $\limsup_n\nu_n(B_A)>0$.
\item For some $\rho>0$, $\limsup_n\E V_\rho(M_n)>0$.
\item For some $\rho>0$, $\limsup_n\Prob\{N_\rho(M_n)=0\}>0$.
\item For some $\rho>0$ and some finite $k$, $\limsup_n\Prob\{N_\rho(M_n)\le k\}>0$.
\end{enumerate}
\end{theorem}

Any one of the conditions gives an affirmative answer to Peres's question. Conversely a plane
solution gives a constant sequence satisfying all four. The proof records finite segments, rays
and complete lines in one closed family. The infinite pieces are parallel and fill a closed union
of lines independent of the two input processes. In its complement the limiting matching is
perfect, either in the whole plane or in strips. Selecting a strip by location supplies exactly
the width bias needed to recover the vector law by stacking independent copies.

\subsection{Local optimality and escape}\label{sec:mainescape}

Call $M$ \emph{$g$-minimal} if no permutation of the blue partners of finitely many pairs
strictly lowers their total $g$-cost. For $b\in\mathbb N$, $b\ge1$, let $\Delta_g(M,b)$ be the
largest saving, including zero, among such permutations with all affected endpoints in
$[-b,b]^2$. Comparisons allow crossings. We call $g$ strictly convex when its unit sphere
contains no nontrivial line segment. Equivalently, equality in its triangle inequality for two
nonzero vectors requires them to point in the same direction. Write
$g^*(a)=\sup_{g(x)\le1}a\cdot x$.

\begin{theorem}[A common face]\label{th:face}
Allow crossings. Two independent unit Poisson processes in the plane admit a stationary
$g$-minimal perfect matching if and only if the boundary of the unit ball of $g$ contains a
nondegenerate line segment. For every such minimal law there is, on a stationary extension, a
translation-invariant random vector $a$ with $g^*(a)=1$ such that almost surely
\begin{equation}\label{eq:face}
 g(r-b)=a\cdot(r-b)\qquad\text{for every }(r,b)\in M .
\end{equation}
Conversely, this equality with a common dual unit vector implies minimality.
\end{theorem}

Thus all normalized blue-to-red vectors $(r-b)/g(r-b)$ lie on one exposed face. The affine
function with slope $a$ calibrates every pair. The face may be random. The existence assertion
imposes no disjointness condition on the drawing.

\begin{theorem}[Escape and oriented alignment]\label{th:escape}
Fix a strictly convex norm $g$ and let $M_n$ be stationary partial matchings with $\tau_n\to0$.
\begin{enumerate}
\item Suppose the matchings are noncrossing and
\begin{equation}\label{eq:local}
 \Prob\{\Delta_g(M_n,b)>\eta\}\longrightarrow0
 \qquad(b\in\mathbb N,\ b\ge1,\ \eta>0).
\end{equation}
Then for all fixed $A,\rho>0$,
\begin{equation}\label{eq:escape}
 \nu_n(B_A)\longrightarrow0,\qquad
 N_\rho(M_n)\xrightarrow{\ \Prob\ }\infty,\qquad
 \E V_\rho(M_n)\longrightarrow0 .
\end{equation}
\item With crossings allowed, if $\tau_n>0$ and $C_n(g)-I_g(\delta_n,u_n)\to0$, then
\eqref{eq:escape} holds and $\E O_\rho(M_n)\to0$.
\item Given $A,\alpha>0$, there exist $b\in\mathbb N$ and $\eta,p,\tau_0,c>0$ depending only on
$A,\alpha,g$ with the following properties. If $\nu(B_A)\ge\alpha$ and $\tau<\tau_0$, every
noncrossing law satisfies $\Prob\{\Delta_g(M,b)>\eta\}\ge p$. For every law, including those with
crossings, $\nu(B_A)\ge\alpha$ and $0<\tau<\tau_0$ imply
\begin{equation}\label{eq:gap}
 C(g)\ge I_g(\delta,u)+c .
\end{equation}
\end{enumerate}
\end{theorem}

For Euclidean length, Li \cite[Theorem 1]{li} proved nonexistence of a stationary minimal perfect
matching, even under integer stationarity. An area-preserving linear change of coordinates gives
the ellipsoidal case under full stationarity. We develop Li's calibration, slope and discrepancy
arguments for general norms, including strictly convex norms with corners. To deduce escape under
\eqref{eq:local} we also need local finiteness of the \emph{partial} matching left by a limit.
Under the additive hypothesis we control the failure of calibration on every observed subsegment.
This yields an oriented result even for edges with neither endpoint nearby.

For related compactness and minimality questions see Holroyd, Janson and W\"astlund \cite{hjw}.
For powers of Euclidean distance with exponent $p>1$, Huesmann, Mattesini and Otto \cite[Theorem
1.3]{hmop} proved nonexistence of a stationary ergodic $p$-cyclically monotone perfect matching
in the plane. The linear cost considered here is sensitive to the faces of the norm ball.

\subsection{The cost of near-full coverage}\label{sec:maincost}

For $s\ge1$ put $n_s=\lfloor s^2\rfloor$. Use two independent samples of $n_s$ independent
uniform points in $Q_s$. Let $B_g(s)$ and $T_g(s)$ denote the expected minimum total cost
\emph{divided by $s^2$} on the ordinary square and on the flat torus, respectively. The torus
metric is
\[
 d_{\mathrm{per}}(x,y)=\min_{z\in\Z^2}g(x-y+sz).
\]
The minimum exists since $g(v)\ge m_g|v|$. We write $\asymp_g$ for bounds in both directions up
to positive constants depending only on $g$.

\begin{theorem}[Stationary comparison]\label{th:stationary}
For every norm $g$ and $0<\tau=\delta+u\le1$, the infimum $I_g(\delta,u)$ is attained by a
noncrossing law. With $s=1/\tau$,
\begin{equation}\label{eq:stationary}
 |I_g(\delta,u)-T_g(s)|+|I_g(\delta,u)-B_g(s)|\le212c_g .
\end{equation}
The ratios to both balanced costs tend to one as $\tau\downarrow0$. For $0<\tau\le10^{-3}$, each
of the minima of $C_2$, $\E X$ and $\E H$ is of order $\sqrt{1+\log(1/\tau)}$ with absolute
positive constants.
\end{theorem}

For fixed matched intensity the first two objectives agree up to a constant factor. The third is
a different norm problem, since $\E H=1-u+C_1$. The upper construction on the axis $\delta=0$ has
maximum length at most $\sqrt2/u$. On the axis $u=0$ we give distance and observation tails for
an explicit construction.

\begin{theorem}[Finite comparison]\label{th:finite}
In the unit square take $N$ independent uniform reds and $N+M$ independent uniform blues, with
independent colours. For integers $N\ge1$, $0\le M\le N$ and $0\le k\le N/2$, let $\mathcal T_g$
be the minimum total $g$-cost of exactly $N-k$ pairs. Put
\[
 P=M+k,\qquad S=\sqrt N,\qquad
 R_*=\max\{1,\min(S,N/P)\},\qquad N/0=+\infty .
\]
Uniformly in these parameters,
\begin{equation}\label{eq:finite}
 \left|\frac{\E\mathcal T_g}{\sqrt N}-T_g(R_*)\right|
 +\left|\frac{\E\mathcal T_g}{\sqrt N}-B_g(R_*)\right|
 \le432c_g ,
\end{equation}
and $\E\mathcal T_g\asymp_g\sqrt{N(1+\log R_*)}$. Noncrossing leaves the optimum unchanged almost
surely. When $R_*\to\infty$, $\E\mathcal T_g/\sqrt N$ is asymptotic to either balanced cost.
\end{theorem}

The balanced planar rate goes back to Ajtai, Koml\'os and Tusn\'ady \cite{akt}. For $k=0$ and
Euclidean cost, Kanoria \cite[Theorem 1, (2) and footnote 3 in the preprint]{kanoria} gives the
outer ranges $M\le N^{1-\varepsilon}$ and $\varepsilon N\le M\le N$ for fixed $0<\varepsilon<1$.
Theorem~\ref{th:finite} closes the intermediate static-surplus gap identified there. For example,
with $M=\lfloor N/\log N\rfloor$ the expected cost per matched red has order
$\sqrt{(1+\log\log N)/N}$. Both comparisons are unconditional. We give the implication of a
specific leading-constant asymptotic on the Euclidean torus in Section~\ref{sec:normalization}.

\begin{corollary}[A uniform observation point]\label{cor:finiteescape}
In the experiment of Theorem~\ref{th:finite} suppose $N\to\infty$, $(M+k)/N\to0$ and $g$ is
strictly convex. Take any matching of $N-k$ pairs whose expected total cost exceeds
$\E\mathcal T_g$ by $o(\sqrt N)$. For every fixed $A,\rho>0$ the expected fraction of reds
matched within $A/\sqrt N$ tends to zero. The number of segments hitting a disk of radius
$\rho/\sqrt N$ about an independent uniform centre tends to infinity in probability, and the
expected supremum of the differences of their oriented unit directions tends to zero.
\end{corollary}

\paragraph{Organization.}
Section~\ref{sec:geometry} proves the recovery theorem. Sections~\ref{sec:tests}
and~\ref{sec:boundary} develop the discrepancy estimates used in both the geometric and cost
arguments. The key estimate bounds how the difference between two optimized values changes when
the input measure changes. Its constant is the distance between the corresponding boundary
traces. Summing over successive nets on the perimeter gives a bounded error per unit area,
uniformly even when a trace is chosen using the points. Sections~\ref{sec:calibration}
and~\ref{sec:escape} prove the common-face and escape theorems. Sections~\ref{sec:cost}
and~\ref{sec:comparison} establish the two cost comparisons. Section~\ref{sec:peres} returns to
Peres's question, and Appendix~\ref{sec:quant} gives finite-scale estimates for disk
observations.

\section{Geometry of a limiting drawing}\label{sec:geometry}

We prove Theorem~\ref{th:recovery}. The first step also applies when crossings are allowed. We
retain the geometry of the segments in addition to the data at the points. This distinction
matters for the event that an observation disk is empty.

\subsection{Compactness of oriented pieces}\label{sec:pieces}

Parametrize an oriented straight piece by $(w,h,\alpha,\beta)$ with
\[
  w\in S^1,\quad h\in\R,\quad
  -\infty\le\alpha\le\beta\le+\infty,\quad\alpha<+\infty,\quad\beta>-\infty.
\]
It consists of $hw^\perp+tw$ for finite $t\in[\alpha,\beta]$, where $w^\perp$ is the
counterclockwise quarter-turn of $w$. Increasing $t$ gives the red-to-blue orientation, including
when a finite endpoint has disappeared. We allow segments (also singletons for topology), rays
and complete lines. With extended-real interval factors this parameter space $P$ is locally
compact, second countable and metrizable, being relatively open in a closed ordered-interval
space. Pieces meeting $B_j$ form a compact set. Indeed $|h|\le j$ and their interval must meet
$[-\sqrt{j^2-h^2},\sqrt{j^2-h^2}]$, a closed constraint excluding both deleted intervals at
infinity. Incidence at a finite point is closed.

Record the closure in $P$ of the set of segment parameters, together with the extra point of the
one-point compactification $P^*$. This is a random compact subset of a compact metric space,
measurable by tests of hitting open sets. For a single matching, every piece added by closure in
$P$ is a line, since convergence of distinct segments to a finite endpoint contradicts local
finiteness of input points. Compact sets containing the extra point form a compact metric space
in Hausdorff distance. Indeed, their distance functions are uniformly bounded and equicontinuous.
Compactness of closest points identifies any uniform limit as distance to its zero set.

Record each input counting measure in the vague topology with a binary mark at each point
indicating use. All coordinates are Polish. The point measures are tight by tightness of the
counts on each bounded ball. Explicitly one can impose finite count bounds on successive integer
balls with summable failure probabilities of arbitrarily small sum. Such bounds yield relative
compactness by extracting convergent finite lists on successive closed balls and testing on their
interiors, allowing multiplicities in the ambient space.

For any convergent sequence of input intensities in our range, Prokhorov's theorem and the
Skorokhod representation theorem give, from any subsequence, a further subsequence coupled to
converge almost surely in all coordinates. The unmarked marginal has the limiting independent
Poisson law by continuity of forgetting marks and convergence of Poisson laws, as can also be
seen by projecting a unit Poisson process on $\R^2\times[0,2]$ below the respective intensity
levels. Translations are continuous on all records. On $P$ they add the appropriate projections
to $h,\alpha,\beta$, preserving $w$. Joint continuity extends to $P^*$ since bounded shifts
cannot bring pieces escaping all compact disks back to a fixed disk. Thus the joint limit is
stationary. These assertions also apply to matchings with crossings.

Write $\mathcal C$ for the limiting family, omitting the compactification point. On the event of
convergence and general position the following assertions hold.
\begin{itemize}
\item Each limiting point in a bounded box free of limiting boundary atoms eventually corresponds
to one nearby point with the same colour and use mark, by isolating the simple atoms in small
disjoint balls and comparing counts. A finite endpoint of a limiting piece must be such a used
point. Each limiting piece is approachable by actual segments along the sequence by Hausdorff
convergence and the definition of closure.
\item Every used point occurs as a finite endpoint, since its incident pieces have a
subsequential limit by compactness near that point. Two different pieces with that same endpoint
would require distinct approximating edges at the unique nearby point, by disjoint parameter
neighbourhoods. Hence the incident pieces converge. No singleton occurs since both colours would
coincide. The finite pairs define a partial matching, with remaining used points exactly the ray
origins. These records are measurable. For a point restricted to $B_j$, incidence as a given
coloured endpoint of some piece in a fixed closed parameter subset of $P$ is a closed test in
point and family by the compactness near $B_j$. Uniqueness and enumeration of the used points
then give measurable incident pieces.
\item Along this coupling the number of segments with red origin in $Q$ and length at most fixed
$A>0$ converges to the corresponding finite-pair count. Indeed there are no limiting boundary
atoms or pairs at distance $A$ almost surely, and a ray has incident approximating lengths
tending to infinity. The same holds with continuous bounded displacement weights on this range.
Expectations converge by uniform integrability from the Poisson red count. With $\nu_f$ the
finite displacement intensity of the limit and $a=\nu_f(\R^2)$, this gives vague convergence on
continuous compactly supported tests and
\begin{equation}\label{eq:mass}
 \lim_{A\to\infty}\lim_j\nu_{n_j}(B_A)=a\le1.
\end{equation}
Here $a$ is a number determined by the limit law. Any countable list of cutoffs works on a common
probability-one set.
\item For noncrossing approximants, no two limiting pieces cross transversely in both relative
interiors. Small subsegments straddling a transverse crossing can be approximated simultaneously,
preserving strict opposite-side inequalities. For finite segments general position excludes all
other contacts as well.
\end{itemize}

The union $T$ of all limiting pieces is closed. For converging trace points the corresponding
pieces meet a common compact disk, so a subsequence converges and incidence passes to the limit.
A compact disk disjoint from $T$ eventually misses every approximating segment by the same
reasoning. Conversely any finite list of distinct pieces meeting an open disk is approached by
distinct actual segments meeting it, by disjoint parameter neighbourhoods. Testing compact disks
also gives measurability of trace distances.

In Theorem~\ref{th:recovery} all limiting use marks are one, since the unused counts in every
integer box converge and their expectations tend to zero. This uses $u_n,\tau_n\to0$, allowing
varying blue intensity directly.

\subsection{Parallelism and completion of rays}\label{sec:parallel}

From now until the end of this section suppose the approximating matchings are noncrossing and
$\tau_n\to0$.

\begin{lemma}[Parallelism]\label{lem:parallel}
Almost surely all infinite pieces in $\mathcal C$ are parallel.
\end{lemma}

\begin{proof}
Otherwise two contain half-lines starting in some $B_j$ in nonparallel directions $u,v$. Choose a
rational vector $z$ strictly inside the cone of positive combinations of $u,-v$, and open arcs
$U,V$ with rational endpoints in turns containing $u,v$. Make the arcs so small that throughout
their closures $|\det(u',v')|$ and both coefficients of $z$ in the basis $(u',-v')$ are bounded
below by a common positive number. There are countably many choices. The event that the disk
contains starts of two such half-lines is measurable. Indeed we can exhaust the arcs by compact
subarcs and use closed incidence for starts in the disk and either direction along a piece.

If this event occurred at both centres $0$ and $nz$ for a sufficiently large positive integer
$n$, the first half-line at zero and the second at $nz$ would cross transversely in their
interiors. Their start difference is $nz$ plus a vector of norm at most $2j$, whose coordinate
errors are bounded uniformly by the determinant bound. Both coefficients are therefore positive.
Fix $n_0$ large enough for this argument to hold for every $n\ge n_0$. The events translated by
$jn_0z$, $j\in\Z$, are then pairwise disjoint up to null sets. Their equal probabilities must be
zero. Taking the countable union proves the claim.
\end{proof}

Let $D$ be the common direction modulo sign with representative $d$ of angle in $[0,\pi)$, and
$e=d^\perp$, taking a fixed default if there are no infinite pieces. These are measurable
invariant data since directions modulo sign of infinite pieces meeting $B_j$ form a compact set,
testable against closed arcs, and we take the first nonempty such set, almost surely a singleton.

\paragraph{Two consequences of stationarity.}
Invariant data in a stationary extension are independent of the Poisson pair. For a bounded input
test in a bounded window, average over shifts $jz$, $1\le j\le n$, with $|z|$ exceeding the
window diameter. Independence on disjoint windows gives convergence to the mean in $L^2$.
Multiplication by any bounded function of invariant data leaves the mixed expectation of each
translate equal to the original mixed expectation. Passing to the limit and using a monotone
class proves independence. Invariance almost surely for each fixed shift suffices.

A translation measurable in invariant data also preserves the joint law. For simple choices
partition into level sets. Approximate a general vector pointwise by simple choices and use
continuity of translation on records and bounded convergence on bounded continuous tests, keeping
the data as an additional coordinate.

\begin{lemma}[Completion of rays]\label{lem:rays}
Every ray is contained in a complete line of the family. The heights of these complete lines in
the transverse coordinate form a closed set $F$, either empty or unbounded in both directions.
\end{lemma}

\begin{proof}
Let $F$ be the set of heights $x\cdot e$ of complete lines in the family. Closedness follows by
taking a subsequence of orientations, and measurability by testing lines in compact height
intervals. For either sign $\sigma=\pm1$ and bounded rational open interval $I$, take the infimum
of $\sigma p\cdot d$ over origins $p$ of rays extending away from $p$ in direction $\sigma d$
with $p\cdot e\in I$, with the empty infimum $+\infty$. This is measurable by
Section~\ref{sec:pieces}. Translation by $t\sigma d$ adds $t$ to the infimum and preserves the
law. Its distribution on finite values is a finite translation-invariant measure, zero by
disjoint integer translates of $[0,1)$. Thus for every nonempty selection the infimum is
$-\infty$, simultaneously for this countable family. Take shrinking such intervals about any ray
height and origins tending arbitrarily far backwards. Along a subsequence of fixed red-to-blue
orientation the pieces converge to a complete line at the specified height. Closedness proves the
assertion. Consequently the infinite pieces have union
\begin{equation}\label{eq:lines}
 S=\{x:x\cdot e\in F\}.
\end{equation}
This includes lines formed by segments with \emph{both endpoints escaping}. If $F\ne\varnothing$
it is unbounded on both sides almost surely, by the same finite-measure argument for its extrema
under shifts by $te$.
\end{proof}

\subsection{Independence and visibility}\label{sec:trace}

The data $G=(D,F)$ are fixed by shifts along $d$ and independent of the Poisson inputs. Indeed
$D$ is independent by Section~\ref{sec:parallel}. Average a bounded window test along $jLd$ with
$L$ larger than the window diameter. Conditionally on $D$ these are independent copies with the
original law, so the average converges to the unconditional mean in $L^2$. Each shift preserves
the joint law and fixes $G$. Multiplying by bounded functions of $G$ gives the assertion as
before. No such independence of matching marks is used.

Conditionally on $G$, almost surely distinct input points have distinct $e$-projections and none
is at a gap endpoint of $F$, since there are countably many gaps. The interior of a finite
segment cannot meet a line at a height in $F$, since the intersection would be transverse. If a
finite segment had an endpoint at a height in $F$, that height would be an endpoint of a
complementary interval. Thus every finite segment lies in one complementary strip (the whole
plane if $F=\varnothing$), and all points outside $S$ have finite partners by the use marks and
\eqref{eq:lines}. All points in $S$ are ray origins. Independence and stationarity give
\begin{equation}\label{eq:area}
 a=\E R(Q\setminus S)=\E |Q\setminus S|
 =\Prob(0\notin S)=\Prob(0\notin T).
\end{equation}
Indeed $T\setminus S$ lies in countably many finite segments of total area zero, so integrate its
indicator over $Q$. Any compact set disjoint from $S$ meets only finitely many finite segments.
Otherwise distinct incident pieces have a convergent subsequence and both endpoints leave every
bounded set, yielding a line meeting that compact set.

Almost surely on $\{0\in S\}$ every open disk about zero meets infinitely many distinct lines.
The isolated points of a closed real set are countable by separation with rational intervals.
Transverse stationarity and integration over a unit interval give probability zero that height
zero is isolated in $F$. Thus for fixed $\rho>0$ and integer $k\ge0$,
\begin{equation}\label{eq:visibility}
\begin{aligned}
 \Prob\{\dist(0,T)>\rho\}
 &\le \liminf_j\Prob\{N_\rho(M_{n_j})=0\}\\
 &\le \limsup_j\Prob\{N_\rho(M_{n_j})\le k\}\le a .
\end{aligned}
\end{equation}

The first inequality follows by persistence of a missed compact disk and Fatou's lemma. On
$\{0\in S\}$ choose $k+1$ distinct lines meeting the disk interior. Their approximants force the
count above $k$ eventually. Reverse Fatou for the bounded indicators and \eqref{eq:area} give the
last inequality.

\subsection{Recovery of the vector law}\label{sec:recovery}

Suppose $\nu_n$ converges vaguely to $\mu$ on the subsequence considered.
Section~\ref{sec:pieces} gives $\nu_f=\mu$. Write $E_0=\{F=\varnothing\}$ and
$E_{\mathrm{gap}}=\{F\ne\varnothing,\ 0\notin F\}$. By \eqref{eq:area},
$m=a=\Prob(E_0)+\Prob(E_{\mathrm{gap}})$.
On $E_0$ all points have finite partners. If it has positive probability the conditional law is
stationary by invariance of $E_0$, and keeps the original Poisson pair by independence. Denote
the resulting perfect displacement law by $\nu_0$. Contributions of null events in the following
formulas are zero.

On $E_{\mathrm{gap}}$ let $(l,r)$ be the gap containing zero and put $W=r-l$. Its endpoints are
measurable as the nearest closed-set points on either side of zero. Section~\ref{sec:parallel}
gives $0<W<\infty$. Conditional on $G$, the input in $l<x\cdot e<r$ is a pair of independent unit
Poisson processes. Every point there belongs to a finite pair inside that strip. In particular,
conditional perfection here holds for almost every realization of $G$ on $E_{\mathrm{gap}}$.

The conditional marked law is invariant under longitudinal translations. For each fixed $t$,
translation by $td$ preserves the law and fixes $G$. Test against functions of $G$ and a
countable determining class of records. The conditional invariances hold simultaneously for all
rational $t$ outside one null set of values of $G$. Continuity of translations and bounded
convergence on bounded continuous tests extend them to every real $t$. Restriction to the
selected strip commutes with these shifts. In particular
\[
 x\mapsto (W x\cdot d,(x\cdot e-l)/W)
\]
gives a horizontally stationary perfect noncrossing solution on $\R\times(0,1)$, locally finite
on compact subsets of the open strip by Section~\ref{sec:trace}. This affine map preserves area
and disjointness. A horizontal shift by $t$ corresponds to a shift by $(t/W)d$.

For recovery we keep the original width and orientation. Sample $G$ given $E_{\mathrm{gap}}$ when
this event has positive probability. Conditional on $G$, take independent copies of the
conditional strip law recentered by subtracting $le$, indexed by $j\in\Z$. Translate copy $j$ by
$(jW+U)e$ for a conditionally independent uniform $U\in[0,W)$. These kernels are measurable by
regular conditional distributions and the measurable restrictions and translations of enumerated
points and pairs. Given $G$, a fixed plane translation shifts all copies longitudinally, changes
the uniform offset modulo $W$ and reindexes copies by an integer determined by $G$ and the old
offset. This preserves the product law with offset. Given $G,U$ the independent strips give the
independent plane Poisson processes by superposition on disjoint portions, since bounded sets
meet finitely many strips and boundaries have zero area. Each segment stays in its own open strip
by convexity. Write $\nu_{\mathrm{gap}}$ for the resulting stationary perfect displacement law
averaged over this experiment.

We next identify the displacement intensity of the copies. This step compares a strip selected by
the origin with a strip sampled in the construction. The possibly small width of the selected
strip enters through the density of the following transport.

For any Borel function $0\le\psi\le1$ on $\R^2$, in the original limit on $\{F\ne\varnothing\}$
let a finite pair of red origin $p$, displacement $v$ and gap $(l_p,r_p)$ send $\psi(v)$
uniformly over
\[
 p\cdot d\le x\cdot d<p\cdot d+1,\qquad l_p<x\cdot e<r_p .
\]
Send zero otherwise. This is covariant and its incoming density at zero is zero off
$E_{\mathrm{gap}}$, while on $E_{\mathrm{gap}}$ it is
\[
 Y_\psi=\frac1W
 \sum_{\substack{(p,b)\ {\mathrm{finite}}\\-1<p\cdot d\le0,\ l<p\cdot e<r}}
 \psi(b-p).
\]
For $\psi=1$ the conditional expected count in the rectangle is $W$, so the density has
conditional mean one for every admissible width outside the conditional null set. In the new
stack use the same transport with the actual strip boundaries included in the stationary records.
Given $G,U$, except for the null offset putting zero on a boundary, its density at zero has the
original conditional law of $Y_\psi$ given $G$. The rectangle sums over the full containing copy
in height and leaves the longitudinal coordinates unchanged. Equating incoming and outgoing
expectations in each experiment gives
\begin{equation}\label{eq:mix}
 \nu_f(\psi)=\Prob(E_0)\nu_0(\psi)+\Prob(E_{\mathrm{gap}})\nu_{\mathrm{gap}}(\psi).
\end{equation}

Since $m=\Prob(E_0)+\Prob(E_{\mathrm{gap}})$, dividing \eqref{eq:mix} by $m>0$ gives precisely
the mixture of perfect laws with displacement law $\mu/m$. Both components have the required
joint input distribution.

The width bias in this argument can also be seen directly. On $\{F\ne\varnothing\}$ enumerate the
gaps $(l,l+w)$ by their first rational in a fixed enumeration. Define a measure $\eta$ on
directions and widths by
\[
 \eta(A)=\E\sum_{\mathrm{gaps}}\ind_{\{0\le l<1,\,(d,w)\in A\}},
\]
with zero contribution when $F=\varnothing$. For $w\ge1/q$ consecutive such starts are at least
$1/q$ apart, so the measure on this range is finite. Under translation by $te$, only $l$ changes
among $l,d,w$, and it increases by $t$. Translation invariance on each width range and then
exhaustion give the mean measure $dl\,\eta(dd,dw)$ of these triples. Integrating
$\ind_{\{l<0<l+w\}}$ in $l$ yields
\[
 \Prob\{E_{\mathrm{gap}},\ (d,W)\in A\}
   =\int_A w\,\eta(dd,dw).
\]
Thus selecting the gap containing the origin already weights the starts by width, even if the
total intensity of starts is infinite.

\paragraph{Realization of all masses.}
To realize zero, tile the plane by rectangles of dimensions $n^3\times(1/n)$ with independent
uniform offset modulo the tile, for integer $n\ge1$. On independent unit inputs use a
maximum-cardinality minimum Euclidean length matching in each tile. Throughout, we break ties on
finite lists by lexicographic coordinate order. The rule is measurable and commutes with
translations. At a transverse crossing exchanging blue partners strictly reduces Euclidean cost
by the two bent paths through the intersection. General position rules out other contacts and
convexity keeps all edges inside tile interiors almost surely. A tile has area $n^2$. The
positive part of its red minus blue count has expectation at most $n/\sqrt2$ by symmetry and
variance $2n^2$. Spreading each unmatched red's unit charge over its tile gives
$u_n\le1/(\sqrt2 n)$. A partner at distance at most $A$ needs a blue in its tile within
horizontal distance $A$. Given the grid and reds, each red's candidate region has area at most
$2A/n$. Thus $\nu_n(B_A)\le1-e^{-2A/n}\le2A/n$. Mixing the $n$th law with probability $1-m$ and
any given perfect law with probability $m$ realizes $m\nu_*$. This proves the claimed
classification.

\subsection{Upper and lower limits}\label{sec:disk}

For $\mathcal L=\limsup$, both sides of \eqref{eq:disk} equal the supremum of the possible
subsequential masses. For $\mathcal L=\liminf$, both equal the infimum. We treat the order of the
limits explicitly.

Let $\mathcal A$ be the nonempty set of values $a$ from all subsequential limit laws.

\paragraph{Bounded displacements.}
For the left side of \eqref{eq:disk} with upper limit, \eqref{eq:mass} gives a lower bound
$\sup\mathcal A$. For each fixed integer $A$ extract from a subsequence realizing the upper
limit. Its limiting bounded-length intensity is at most its $a$, proving the reverse bound.
Integer radii suffice by monotonicity. With lower limit the left side is at most
$\inf\mathcal A$. If its value is $b$, choose increasing $n_j$ with $\nu_{n_j}(B_j)\le b+1/j$ by
the definition of lower limit at each fixed $j$. Any further coupled limit has each
bounded-length intensity at most $b$, hence $a\le b$.

\paragraph{Small disks.}
For the right side with upper limit, \eqref{eq:visibility} bounds each fixed-radius upper limit
by $\sup\mathcal A$ upon extracting from a realizing subsequence. The reverse bound follows for
each coupled limit by letting $\rho\downarrow0$ on the left of \eqref{eq:visibility}, using
closedness, continuity from below and \eqref{eq:area}. With lower limit the right side is at most
every $a$ by \eqref{eq:visibility}. Write $b'$ for that side and choose increasing $n_j$ with
$\Prob(N_{1/j}(M_{n_j})\le k)\le b'+1/j$. In a further coupling, on $0\notin T$ some fixed
positive rational radius depending on the realization gives a disk missed eventually, hence the
disks of radii $1/j$ are missed eventually. Fatou gives $a\le b'$. This proves \eqref{eq:disk}.
Under vague convergence all $a$ equal the same limiting mass, by uniqueness of the finite-pair
intensity on compactly supported tests.

\paragraph{Angular criterion.}
The equivalence of conditions 1, 3 and 4 follows from \eqref{eq:disk} and monotonicity. If 1
fails, in every coupled limit the finite red intensity is zero, so all pieces are infinite almost
surely. Along that coupling $V_\rho\to0$ for fixed $\rho$. Otherwise two segments with
determinant bounded away from zero have subsequential limits by compactness near $B_\rho$,
contradicting parallelism. Bounded convergence and subsequence extraction give $2\Rightarrow1$.
Conversely, if 1 holds some limit law has positive finite intensity. In a sufficiently large disk
the expected number of red origins of finite pairs exceeds one by stationarity. With positive
probability there are at least two such origins in its interior. Their finite edges have positive
absolute directional determinant by general position. Convergence of incident pieces implies a
strictly positive lower limit of $V_\rho$ on that event for that disk. Fatou gives 2. This proves
Theorem~\ref{th:recovery}.

\subsection{The full section of a strip}\label{sec:strip}

For a stationary noncrossing perfect law in the plane, use its constant sequence in
Section~\ref{sec:pieces}. No rays are added and the trace equals the closure of the drawn union,
by approximation and closedness. Its area is zero almost surely by \eqref{eq:area}, stationarity
and exhaustion. Some compact set meets infinitely many segments exactly when the family contains
a line. Indeed distinct edges meeting a compact set have a subsequential limit with neither
endpoint finite, and a line gives infinitely many approximating edges meeting a fixed larger
disk.

We will need the following form of the strip obstruction of Holroyd \cite{holroyd}.

\begin{lemma}[Full vertical section]\label{lem:strip}
A horizontally stationary perfect matching of two independent unit Poisson processes on
$\R\times(0,1)$ has positive probability of infinitely many edges meeting $\{0\}\times(0,1)$.
Crossings are allowed.
\end{lemma}

\begin{proof}
Let $C(x)$ be the count on the full section at abscissa $x$. If $C(0)<\infty$ almost surely, then
$C(0)+C(n)$ would be tight as $n$ varies, by stationarity and the union bound. Perfection gives
\[
 |R((0,n)\times(0,1))-B((0,n)\times(0,1))|\le C(0)+C(n)
\]
almost surely for all positive integers $n$, since every pair with just one endpoint in the
rectangle meets a vertical side. The difference on the left before taking the absolute value,
divided by $\sqrt{2n}$, converges in law to a standard normal random variable by the central
limit theorem applied to unit strips. This contradicts tightness.
\end{proof}

The full section approaches both boundary lines. A matching can therefore be locally finite on
compact subsets of the open strip and still have infinitely many hits on the section.

In particular a plane solution with positive probability of infinitely many hits on some compact
set gives a strip solution locally finite on compact subsets of the open strip. On the event of
lines, $0\notin F$ almost surely by \eqref{eq:area}, so Section~\ref{sec:recovery} applies.
Conversely any horizontally stationary noncrossing strip solution gives such a plane solution by
independent unit-width stacking and uniform offset as in Section~\ref{sec:recovery}, using the
full section of copy zero and the preceding obstruction.

\section{Lipschitz tests and planar fluctuations}\label{sec:tests}

Two classes of Lipschitz tests will be used. With one value fixed, the optimal integral controls
unconstrained transport in a square. With boundary values fixed to zero, the tests can be pasted
across squares without any loss in their Lipschitz bound. We first establish the common order of
these two suprema and their connection with truncated stationary costs.

\subsection{Finite matching duality}\label{sec:dual}

A function is $g$-Lipschitz if $|f(x)-f(y)|\le g(x-y)$, written $\Lip_g f\le1$. We give the
finite duality argument since we will also need a measurable potential on the whole plane.

\begin{lemma}[Finite injection]\label{lem:dual}
For finite lists with $n_R\le n_B$, the minimum total $g$-length of an injection of reds into
blues is
\begin{equation}\label{eq:injection}
 \sup_{f\ge0,\ \Lip_g f\le1}\int f\,d(R-B).
\end{equation}

The supremum is attained by a measurable choice of test. The identity holds in any metric space
with the corresponding Lipschitz bound.
\end{lemma}

\begin{proof}
For any assignment, bound matched differences by their costs and subtract nonnegative values at
leftover blues. Conversely add $n_B-n_R$ dummy red rows having all costs zero. Index the blue
columns so that an optimal permutation is diagonal with entries $c_{ii}$ of the cost matrix $c$.
If there are no columns both sides vanish. The directed graph with arc $j\to i$ of weight
$c_{ij}-c_{ii}$ has no negative cycle since permuting columns around a negative simple cycle
improves the diagonal. Add a source with zero-weight arcs to all vertices and take shortest path
distances $p_i$, well-defined by deleting cycles. Subtract their minimum. Now $p_i\ge0$ and
$p_i-p_j\le c_{ij}-c_{ii}$ for all $i,j$, so every dummy row has $p_i=0$. The function
\[
 f(x)=\min_j\{g(x-b_j)+p_j\}
\]
is nonnegative and $g$-Lipschitz with $f(r_i)=c_{ii}+p_i$ for real rows and $f(b_j)\le p_j$.
Summing these bounds and using $p_i=0$ on dummy rows gives at least the diagonal total. A fixed
ordering of the finitely many permutations and simple paths gives measurability. For equal counts
a constant shift has no effect, so one may anchor the test at a chosen point.
\end{proof}

For a signed measure $D$ of finite variation in $Q_s$ let
\[
 A_g(s,D)=\sup_{f(0)=0,\ \Lip_g f\le1}\int f\,dD
\]
on the closed square, with lower left corner as zero on translated cells. The class is symmetric
and compact in the uniform topology by the anchor and equicontinuity. All suprema over fixed
compact classes are measurable by countable dense subsets. The least cost among
maximum-cardinality matchings is at most $A_g(s,R-B)$. Take the smaller colour as demand in
\eqref{eq:injection}, then subtract the nonnegative corner value, which can only raise the
integral against demand minus supply. For equal counts we have equality.

For a pair of independent unit Poisson processes write $D_0=R-B_0$. With tests on $\overline Q_s$
put
\[
 \begin{aligned}
 F_g(s)&=s^{-2}\E A_g(s,D_0),\\
 D_g(s)&=s^{-2}\E\sup_{\Lip_g f\le1,\ f|_{\partial Q_s}=0}
                     \int_{Q_s} f\,dD_0 .
 \end{aligned}
\]
Here and below $\partial Q_s$ is the boundary of the closed square. The zero-boundary class is
contained in the anchored class, so $D_g(s)\le F_g(s)$.

\subsection{A dyadic field estimate}\label{sec:field}

In the next estimate the random field represents the fluctuations on all scales above unit
length. Its energy will also control the correlation of the input with a stationary potential in
Section~\ref{sec:saturation}. The construction follows the dyadic divergence argument of Li
\cite[Lemma 5]{li}.

\begin{lemma}[Energy bound]\label{lem:field}
For $s\ge1$ let $L_s$ be the least total Euclidean cost among maximum-cardinality matchings on
$Q_s$. For independent Poisson inputs of intensities $1,1+\delta$,
\begin{equation}\label{eq:moments}
 \begin{aligned}
  \E L_s^2 &\le20s^4(1+\log s) &&(0\le\delta\le1),\\
  \|A_g(s,R-B)\|_{L^2(\Prob)}
     &\le K_gs^2\sqrt{1+\log s} &&(\delta=0).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Write $D=R-B$ and $d_j$ for the piecewise constant density having the same masses as $D$ on
dyadic subsquares of side $s2^{-j}$. Set $J=\lceil\log_2 s\rceil$ and $d_0=D(Q_s)/s^2$. For any
test with Euclidean Lipschitz constant $c$, replacing $D$ by $d_Jdx$ changes its integral by at
most
$c\sqrt{2/3}\,(R(Q_s)+B(Q_s))$.
Each final cell has side at most one, and the mean squared distance from any point to a uniform
point in its cell is at most $2/3$ by the two coordinate integrals. This error bound has
$L^2(\Prob)$ norm at most $c\sqrt8 s^2$, since the total count has mean at most $3s^2$ and second
moment at most $9s^4+3s^2\le12s^4$.

On each level-$j$ parent of side $h$ in local coordinates write $q=d_{j+1}-d_j$,
$\bar q(y)=h^{-1}\int_0^h q(x,y)\,dx$. Define
\[
 V_j(x,y)=\left(\int_0^x(q(t,y)-\bar q(y))\,dt,\ \int_0^y\bar q(t)\,dt\right).
\]
The respective components vanish at both ends of their integration coordinates, using zero total
mass on the parent. Integration by parts on lines gives $\int f q=-\int\nabla f\cdot V_j$ there.
For mean-zero $b$ on $[0,h]$,
\[
 \int_0^h\left|\int_0^x b(t)\,dt\right|^2dx\le(h^2/6)\int_0^h |b(t)|^2\,dt.
\]
Use the kernel $\ind_{\{t\le x\}}-x/h$, whose squared integral in $t$ is $x(1-x/h)$, then
integrate in $x$. Applying this twice and using orthogonality of $q-\bar q$ and $\bar q$ bounds
the parent field energy by $(h^2/6)\int q^2$.

Choose an orthonormal basis of the three-dimensional space of functions supported on the parent,
constant on each of its four children and of mean zero. The coefficient of $q$ along a basis
vector $\phi$ is $\int\phi\,dD$. For deterministic step functions $\phi,\psi$, independence of
Poisson counts gives covariance $(2+\delta)\int\phi\psi$ for their integrals against $D$. Each
coefficient has mean zero and variance $2+\delta$, hence
$\E\int_{\mathrm{parent}}q^2=3(2+\delta)\le9$. Basis functions at different levels are orthogonal
since the coarser one is constant on the finer parent. Their coefficients are uncorrelated. The
fields are deterministic linear functions of these coefficients, so expected spatial cross terms
vanish. Summing over the $(s/h)^2$ parents at each level gives
\begin{equation}\label{eq:energy}
 \E\int_{Q_s}\left|\sum_{j=0}^{J-1}V_j\right|^2\le(3/2)Js^2.
\end{equation}
At $s=1$ the sum is empty. Telescoping the densities yields the pathwise identity
\begin{equation}\label{eq:fields}
 \int f\,dD
 =d_0\int_{Q_s}f\,dx
  -\int_{Q_s}\nabla f\cdot\sum_{j=0}^{J-1}V_j\,dx
  +\int_{Q_s} f\,(dD-d_J\,dx).
\end{equation}
For a test of Euclidean Lipschitz constant $c$ the middle term is bounded in absolute value by
$cs\|\sum_j V_j\|_{L^2(Q_s)}$ by Cauchy--Schwarz. This remains true for a test chosen from the
input.

For maximum cardinality the constant-density contribution in \eqref{eq:injection} is nonpositive
with the smaller colour as demand. Dropping it gives the $L^2(\Prob)$ cost bound
$s^2(\sqrt8+\sqrt{3J/2})$. Since $J\le(1+\log s)/\log 2$ and $(\sqrt8+\sqrt{3/(2\log 2)})^2<20$,
the first claim follows. For anchored tests take $c=c_g$ and retain the constant contribution,
bounded by $\sqrt2 c_gs |D(Q_s)|$. At $\delta=0$ its $L^2(\Prob)$ norm is at most $2c_gs^2$,
proving \eqref{eq:moments}.
\end{proof}

\subsection{Supported tests and stationary charges}\label{sec:transport}

Thin blues with independent retention probability $1/(1+\delta)$ conditional on the original
records. Retained $B_0$ and removed $B_+$ are independent Poisson processes of intensities
$1,\delta$ independent of $R$. On a set of area $a$ their joint generating function is
$\exp\{a(z-1)+\delta a(w-1)\}$ by conditioning on the total, and disjoint sets use independent
counts and coins. Keep the original matching. Put $D_0=R-B_0$ and denote the original unmatched
processes by $U_R,U_B$.

Tile by $s$-squares with independent uniform offset. In each square, in local coordinates, select
by the same measurable rule a test on the closed square, zero on its boundary, with supremum norm
at most $b$ and Euclidean Lipschitz constant at most $c$. The choices may depend on the input
restrictions. Joining them gives a stationary globally $c$-Lipschitz field $f$ by subdivision of
a joining line segment at grid boundaries, including the zero values for a segment on a grid
line. The same holds for any common norm Lipschitz bound since lengths on a straight segment add.
Write $f_s$ for the resulting test on an ordinary square. Then
\begin{equation}\label{eq:charge}
 \begin{aligned}
 s^{-2}\E\int_{Q_s} f_s\,dD_0
 &=\E\int_Q f\,dD_0\\
 &=\E\sum_{\substack{(r,b')\in M\\r\in Q}}\big(f(r)-f(b')\big)
     +\E\int_Q f\,d(U_R-U_B+B_+).
 \end{aligned}
\end{equation}
Spread signed charges over their tiles for the first equality and transfer matched blue charges
to their red partners for the second. Boundedness and finite intensities give absolute
integrability. The last expectation has absolute value at most $b(u+\tau+\delta)=2b\tau$.
Therefore if also $2b\le cs$,
\begin{equation}\label{eq:bound}
 s^{-2}\E\int_{Q_s} f_s\,dD_0\le cJ_s+2b\tau .
\end{equation}

Use the closed-square boundary. Zero-boundary tests have $|f|\le c_gs/2$ by going to a nearest
side. Take the first test within $1/j$ of the supremum in a fixed countable dense set of the
compact class. The expected approximation error divided by area is at most $1/(js^2)$. Sending
$j\to\infty$ in \eqref{eq:charge} with the norm bound and in \eqref{eq:bound} with $c=1$ gives
\begin{equation}\label{eq:paste}
 D_g(s)\le C(g)+c_g\tau s,\qquad D_{|\cdot|}(s)\le J_s+\tau s .
\end{equation}
Each matched edge is charged just once, including edges between different tiles.

We record a second application of the displacement intensity. It turns a question about the
number of segments visible in a window into a cost problem.

\begin{lemma}[Observation cost]\label{lem:hits}
For every stationary partial matching, with crossings allowed, Tonelli and the displacement
factorization give
\begin{equation}\label{eq:hits}
 \E H=\int |[0,1]^2+[0,-v]|\,\nu(dv)
 =\lambda+\int (|v_1|+|v_2|)\,\nu(dv)=\lambda+C_1.
\end{equation}
\end{lemma}

\begin{proof}
The possible origins form the indicated Minkowski sum. For $v\ne0$, slice parallel to $v$. Each
nonempty slice interval gains length $|v|$, and the range of slice heights has length
$(|v_1|+|v_2|)/|v|$ by projection onto $v^\perp/|v|$. For $v=0$ the area is one. Thus
$\lambda+C_2\le\E H\le\lambda+\sqrt2 C_2$, including infinite values. For any compact convex body
$K$ with interior the same argument gives $\lambda|K|+C(g_K)$ with
$g_K(v)=\max_{x,y\in K}\det(v,x-y)$, a norm since $K-K$ is symmetric and contains a neighbourhood
of zero.
\end{proof}

\subsection{A lower bound at every scale}\label{sec:stopping}

Holroyd, Pemantle, Peres and Schramm \cite[Theorem 2]{hpps} proved the infinite first moment for
perfect matching in dimension two. We require a truncated bound that remains uniform when either
colour has unused points. For a supported discrepancy bound on large dyadic squares see Huesmann,
Mattesini and Otto \cite[Lemma 2.5]{hmo}. We give a stopped multiscale construction with explicit
constants, using the gradient threshold method of Li \cite[Lemma 4]{li}.

\begin{proposition}[Truncated cost]\label{prop:truncated}
For any stationary partial matching, without a noncrossing hypothesis, put $L=4^n$, $K=n+1$ for
an integer $n\ge0$ (so $K$ here counts levels). If $\tau L\le1/1000$, then
\begin{equation}\label{eq:truncated}
 J_L\ge \frac{\sqrt K}{3\,000\,000}.
\end{equation}
In particular at $\delta=u=0$ every stationary perfect matching has infinite $C_2$ and infinite
$\E H$.

Moreover, there are constants $k_g,K_g>0$ such that for every $s\ge1$,
\begin{equation}\label{eq:order}
 k_g\sqrt{1+\log s}\le D_g(s)\le F_g(s)\le K_g\sqrt{1+\log s}.
\end{equation}
\end{proposition}

\begin{proof}
In $Q_L$ take nested squares of sides $h=L/4^j$ for $0\le j\le n$. For each such square $P$ with
lower left corner $z$ set
\[
 H_P(x)=h\psi((x-z)/h),\qquad \psi(a,b)=a(1-a)b(1-b)
 \quad(0\le a,b\le1),
\]
extending by zero. In its interior $|\nabla H_P|\le\sqrt2/4$, the Hessian operator norm is at
most $3/(2h)$ by the two row sums, $0\le H_P\le h/16$, and $\int_P\nabla H_P=0$ by the boundary
values. For $Y_P=\int H_P\,dD_0$,
\[
 \begin{aligned}
 \E Y_P&=0,\qquad \sigma_P^2=\E Y_P^2=2\int H_P^2=h^4/450,\\
 \E Y_P^4&=3\sigma_P^4+2\int H_P^4\le5\sigma_P^4.
 \end{aligned}
\]
Indeed the logarithm of the moment generating function is $\int(e^{tH_P}+e^{-tH_P}-2)dx$ by
independent counts for step functions and bounded approximation on fixed support, dominated by an
exponential of the finite Poisson count. Expand to order four, use $\int_0^1 a^2(1-a)^2da=1/30$
and $2\int H_P^4\le(h/16)^2\sigma_P^2\le2\sigma_P^4$ since $h\ge1$. H\"older gives
$\E Y_P^2\le(\E|Y_P|)^{2/3}(\E Y_P^4)^{1/3}$, hence
\begin{equation}\label{eq:osc}
 \E|Y_P|\ge h^2/\sqrt{2250}>h^2/50.
\end{equation}

Start from zero and proceed from coarse to fine. Stop $P$ and all descendants if the supremum of
the preceding gradient norm in the interior of $P$ exceeds $512\sqrt K$. On every unstopped $P$
add $\operatorname{sign}(Y_P)H_P$ with $\operatorname{sign}(0)=0$. These decisions are measurable
since the preceding sum is polynomial in the interior. On the first level nothing is stopped. For
any coefficients of modulus at most one on the strict ancestors the gradient oscillation within
$P$ is at most
\begin{equation}\label{eq:oscgrad}
 \sum_{i\ge1}\frac{3\sqrt2 h}{2\cdot4^i h}=\sqrt2/2<1.
\end{equation}
On each newly used square the added gradient has squared integral at most $|P|/8$. In its cross
term with the preceding gradient subtract the latter's value at any fixed interior point, since
the added gradient integrates to zero. By \eqref{eq:oscgrad} twice the cross integral in absolute
value is at most $2(\sqrt2/4)|P|$. The increase in energy is therefore less than $2|P|$. Summing
over disjoint squares and levels bounds the squared gradient integral at every stage by $2KL^2$.
Throughout the interior of a square where stopping first occurs, the preceding gradient has
magnitude at least $512\sqrt K-1\ge511\sqrt K$ and stays frozen there. Thus the stopped area
fraction including inherited stops is at most $2/511^2$ by the energy bound just before each
addition.

At a level of side $h$, if $I_P$ denotes the stopping indicator including inherited stops,
Cauchy--Schwarz in probability and then over the $L^2/h^2$ squares gives
\[
 \sum_P\E[I_P|Y_P|]\le\sum_P\sigma_P\sqrt{\E I_P}
 \le L^2\frac{\sqrt2}{511\sqrt{450}}.
\]
Subtract this bound from $L^2/50$ to obtain gain exceeding $L^2/60$ at each level, without
independence of stopping and sign. The final test $f_L$ obeys
\begin{equation}\label{eq:gain}
 \E\int f_L\,dD_0\ge KL^2/60,\qquad
 \|f_L\|_\infty\le L/12,\qquad \Lip(f_L)\le513\sqrt K .
\end{equation}
The amplitude is bounded by the geometric sum of $h/16$. The last permitted gradient increment
has size at most $\sqrt2/4$ and the pre-increment supremum was at most $512\sqrt K$. Continuity
and subdivision across the finite grid give the Lipschitz bound, with grid-line cases obtained by
approximation. The test vanishes on the square boundary.

Apply \eqref{eq:bound} with $s=L$, $b=L/12$ and $c=513\sqrt K$. Then
\[
 513\sqrt K\, J_L\ge K/60-\tau L/6\ge K(1/60-1/6000).
\]
This implies \eqref{eq:truncated}, including $K=1$. At $\tau=0$ let $n\to\infty$ and use monotone
convergence and \eqref{eq:hits}. Normalizing \eqref{eq:gain} also yields
\begin{equation}\label{eq:normalized}
 D_{|\cdot|}(4^n)\ge\sqrt{n+1}/(60\cdot513).
\end{equation}

For $s\ge1$ put a normalized test of side $4^{\lfloor\log_4 s\rfloor}$ in a corner of $Q_s$ and
extend by zero. The area fraction is at least $1/16$, and
$1+\log s\le(1+\log4)(1+\lfloor\log_4 s\rfloor)$. Multiply the Euclidean test by $m_g$ for the
lower bound, use inclusion and \eqref{eq:moments} for the upper bounds, and obtain
\eqref{eq:order}.
\end{proof}

\section{A uniform comparison for prescribed boundary values}\label{sec:boundary}

The square has a one-dimensional boundary. At relative resolution $\varepsilon$ its Lipschitz
traces have log covering number $O(\varepsilon^{-1})$. To exploit this fact we need control of
increments of the \emph{optimized} integrals as the trace varies. We first prove a deterministic
estimate for these increments, then sum the fluctuations over all resolutions.

Huang, Wang, Wu and Meng \cite[Proposition 5.1]{hwwm} compare periodic and Neumann Gaussian
widths using a net on the full square and a boundary modification. Their upper error is
$O(1+m_N(L)^{1/3})$ in the notation of that paper. Here the random measure is the empirical input
itself and the error per area is bounded. For the quadratic planar problem see Ambrosio, Goldman
and Trevisan \cite{agt}. For comparisons of limiting transport constants in dimension at least
three see Huesmann and Wachtel \cite[Theorem 1.2]{hw}. The logarithmic divergence in the plane
makes the additive scale relevant here.

\subsection{Stability under changes of the input}\label{sec:stability}

Let $\mathcal F$ be the compact set of anchored $g$-Lipschitz functions and $\mathcal B$ the
compact space of their boundary traces in uniform distance. For $\alpha\in\mathcal B$ and finite
signed $D$, put
\[
 Z_\alpha(D)=\max_{f\in\mathcal F,\ f|_{\partial Q_s}=\alpha}\int f\,dD .
\]
Each fibre is nonempty and compact. The zero trace gives $Z_0$. For fixed trace, measurability
follows by separability. If $D$ and $-D$ have the same distribution and the expectations exist,
sign reversal gives $\E Z_{\alpha}(D)=\E Z_{-\alpha}(D)$. Averaging a maximizer for $\alpha$ with
one for $-\alpha$ at the \emph{same} input gives an admissible zero-trace function. Therefore
\begin{equation}\label{eq:symmetry}
 \E Z_\alpha(D)\le \E Z_0(D).
\end{equation}

\begin{lemma}[Trace stability]\label{lem:stability}
For two traces let $h=\|\alpha-\beta\|_\infty$. For arbitrary finite signed measures $D,D'$ we have
\begin{equation}\label{eq:stability}
 |(Z_\alpha-Z_\beta)(D)-(Z_\alpha-Z_\beta)(D')|
 \le h\,\|D-D'\|_{\TV}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $f$ optimal for $(\alpha,D)$ and $p$ optimal for $(\beta,D')$. Define
\[
 \widehat f=\max(p-h,\min(p+h,f)),\qquad
 \widehat p=\max(f-h,\min(f+h,p)).
\]
Maxima and minima preserve the Lipschitz bound because each input function satisfies both
one-sided difference bounds. The two traces are unchanged, including the anchor. Where
$|f-p|\le h$ both functions are unchanged. Where $f>p+h$ the new pair is $(p+h,f-h)$, and where
$p>f+h$ it is $(p-h,f+h)$. In all three cases
\[
 \widehat f+\widehat p=f+p,\qquad
 f-\widehat p=\widehat f-p,\qquad |f-\widehat p|\le h.
\]
Compare $Z_\beta(D)$ to $\int\widehat p\,dD$ and $Z_\alpha(D')$ to $\int\widehat f\,dD'$. The
signed difference on the left of \eqref{eq:stability} before absolute values is at most
$\int(f-\widehat p)\,d(D-D')\le h\|D-D'\|_{\TV}$.

Interchanging $D,D'$ proves \eqref{eq:stability}.
\end{proof}

Taking $D'=0$ in \eqref{eq:stability} shows that the value is continuous in the trace, with
Lipschitz constant $\|D\|_{\TV}$. Thus the suprema below can be taken over countable dense sets.
The same holds after taking expectations when $\E\|D\|_{\TV}<\infty$. Notice that the right side
of \eqref{eq:stability} depends on the distance \emph{between} the traces. Bounding the two
changes of optimized values separately would put the diameter of the square in its place.

\subsection{Summing over perimeter nets}\label{sec:chaining}

\begin{proposition}[Boundary comparison and uniform fluctuations]\label{prop:trace}
For every norm $g$ and all $s\ge1$,
\begin{equation}\label{eq:boundary}
 0\le F_g(s)-D_g(s)\le94 c_g.
\end{equation}

Write $z_s(\alpha)=\E Z_\alpha(D_0)$ for the deterministic mean at a fixed trace. Then, with $K$
absolute,
\begin{equation}\label{eq:centered}
 \E\sup_{\alpha\in\mathcal B}|Z_\alpha(D_0)-z_s(\alpha)|\le K c_gs^2 .
\end{equation}

In particular the bound in \eqref{eq:centered} applies at a trace that is itself a function of
the input.
\end{proposition}

\begin{proof}
First consider a random measure $\xi=\sum_{i=1}^q \epsilon_i\sigma_i$, where the $\sigma_i$ are
fixed finite signed measures on the closed square and the $\epsilon_i$ are independent symmetric
signs. Write $V=(\sum_i\|\sigma_i\|_{\TV}^2)^{1/2}$ and $h=\|\alpha-\beta\|_\infty$.

Set $X_\alpha=Z_\alpha(\xi)-\E Z_\alpha(\xi)$. By \eqref{eq:stability} changing sign $i$ changes
$Z_\alpha-Z_\beta$ by at most $2h\|\sigma_i\|_{\TV}$. Reveal the signs in order. With the past
fixed, the two conditional averages over future signs differ by at most this same bound by using
identical future signs. The corresponding martingale difference is conditionally symmetric with
magnitude at most $h\|\sigma_i\|_{\TV}$. As $\cosh x\le e^{x^2/2}$ by the power series, iterating
conditional expectations yields
\[
 \E e^{t(X_\alpha-X_\beta)}
 \le e^{t^2 h^2 V^2/2}\qquad(t\in\R).
\]
For any nonempty finite list of $N$ such increments at distances at most $r$, the expected
maximum of their absolute values is at most $rV\sqrt{2\log(2N)}$. Indeed bound the exponential of
the maximum by the sum of the exponentials with both signs over the list and apply Jensen to get
$\log(2N)/t+tr^2V^2/2$ for $t>0$. Minimize in $t$, with the case $rV=0$ immediate from
\eqref{eq:stability}.

For $j\ge1$ walk around the perimeter in $4m$ steps of length $s/m$, $m=2^j$, starting at the
anchor. Round values at the vertices to nearest multiples of $c_gs/m$, with fixed tie rule. The
first integer is zero and successive integers differ by at most two, by the Lipschitz bound and
two rounding errors. There are at most $5^{4m}$ codes. Choose one actual trace from each nonempty
code. Two traces with that code differ by at most $c_gs/m$ at vertices and by at most $2c_gs/m$
elsewhere on the boundary, by using the nearest vertex within distance $s/(2m)$. Denote the
finite representative set by $\mathcal B_j$ and the representative of $\alpha$ by $\pi_j\alpha$.
Use $\mathcal B_0=\{0\}$, $\pi_0\alpha=0$, since $\|\alpha\|_\infty\le\sqrt2 c_gs$. Thus
\[
 \|\pi_j\alpha-\pi_{j-1}\alpha\|_\infty\le6c_gs\,2^{-j},\qquad
 |\mathcal B_j|\,|\mathcal B_{j-1}|\le5^{6\cdot2^j}.
\]
Take the maximum $Y_j$ of absolute increments over pairs of representatives at these two levels
satisfying that distance bound. This finite set contains every consecutive pair in the
approximations, so
\[
 \E Y_j
 \le6 c_gs V\,2^{-j/2}\sqrt{2(\log2+6\log5)} .
\]
By continuity in trace, telescoping along $\pi_j\alpha$ and passing to the limit gives
$\sup_\alpha|X_\alpha-X_0|\le\sum_{j\ge1}Y_j$ pathwise. Tonelli and
$\sum_{j\ge1}2^{-j/2}=1+\sqrt2$ bound its expectation by $Kc_gs V$. By \eqref{eq:symmetry} the
same bound holds for $\E[\sup_\alpha Z_\alpha(\xi)-Z_0(\xi)]$. This includes the empty sum of
signs, for which both suprema vanish.

For $D_0$ condition on the superposed uncoloured process. Its count $q$ is Poisson of mean $2s^2$
and the signs of its enumerated atoms are conditionally independent fair signs, by Poisson
splitting. Use point masses for $\sigma_i$, giving $\E V=\E\sqrt q\le\sqrt2 s$. Divide by $s^2$.
The lower bound is inclusion. The resulting upper coefficient is
\[
 6\sqrt2(1+\sqrt2)\sqrt{2(\log2+6\log5)}<94 ,
\]
which proves \eqref{eq:boundary}. For two lists of $n$ points with all $2n$ locations independent
and identically distributed, random independent swaps within corresponding pairs preserve the law
and give the same estimate with $V\le2\sqrt n$ by taking the differences of two point masses.

\paragraph{Uniform centering.}
Take an independent copy $D'_0$. Conditional Jensen bounds the left side of \eqref{eq:centered}
by $\E\sup_\alpha|W_\alpha|$, where $W_\alpha=Z_\alpha(D_0)-Z_\alpha(D'_0)$. Given the pooled
points with their colours, the labels assigning points to the two copies are independent fair
coins. Interchanging the copies shows every $W_\alpha$ has conditional mean zero. Switching one
label moves one signed atom from one copy to the other, changing $W_\alpha-W_\beta$ by at most
$2\|\alpha-\beta\|_\infty$ by \eqref{eq:stability}. The martingale bound and the same perimeter
nets bound the conditional expectation of $\sup_\alpha|W_\alpha-W_0|$ by $Kc_gs\sqrt q$, now with
$q$ the pooled count. Indeed the telescoping bound used absolute increments throughout. A label
change affects $W_0$ by at most $c_gs$ by the zero-boundary amplitude, so the one-variable
martingale estimate bounds its conditional mean absolute value by $Kc_gs\sqrt q$ as well. Since
$\E\sqrt q\le 2s$, this proves \eqref{eq:centered}. For two independent samples of $n$ points per
colour the analogous bound is $Kc_gs\sqrt n$. Pool each observation with its independent copy and
exchange them by a fair coin. Each switch exchanges one observation in each copy, with total
variation change at most four across both copies. The same proof applies with $2n$ coins and
doubled increment bounds.
\end{proof}

\begin{remark}
These estimates concern expectations. For instance on an integer side $s$ put $s^2$ blues at
abscissa $b$ and equally many reds at abscissa $s-b$ at the same distinct heights in $(b,s-b)$,
where $0<b<s/4$. The free Euclidean optimum per area is $s-2b$ by horizontal pairing and the
coordinate test. The zero-trace supremum per area is $2b$ by the amplitude at these points and by
clipping the horizontal coordinate minus $s/2$ between plus and minus the distance to the
boundary. Horizontal pairing through the seam and the periodic extension of that test show the
torus cost is also $2b$. Thus no uniform deterministic comparison follows.
\end{remark}

\section{Stationary potentials and the common face}\label{sec:calibration}

We now prove Theorem~\ref{th:face}. A minimal matching has a Lipschitz potential with stationary
increments. Its macroscopic slope lies in the dual ball. If this slope is interior, the boundary
values on a large square leave room for a supported test on the central half of the square. For a
perfect matching this contradicts an upper bound on the correlation of a stationary potential
with the input discrepancy. Once the slope is on the dual sphere, a separate argument in the
transverse coordinate proves that the potential is affine.

The calibration and smoothing steps below follow Li \cite[Lemmas 2--5]{li}. We give the arguments
for general norms and partial matchings where applicable. Proposition~\ref{prop:trace} will let
us work directly with the random boundary trace.

\subsection{A stationary calibration}\label{sec:potential}

Use the action $T_z$ subtracting $z$ from locations and sending $f$ to $f(\,\cdot+z)-f(z)$.
Invariance of the joint law under this action means that the potential has stationary increments
jointly with the input and the matching.

\begin{lemma}[Calibration]\label{lem:potential}
For any stationary $g$-minimal partial matching there is a stationary extension carrying a
$g$-Lipschitz function $f$ with
\begin{equation}\label{eq:cal}
 f(0)=0,\qquad f(r)-f(b)=g(r-b)\quad((r,b)\in M).
\end{equation}
\end{lemma}

\begin{proof}
First impose \eqref{eq:cal} on all pairs with endpoints in $[-j,j]^2$. Minimality and
\eqref{eq:injection} give a potential on the whole plane, anchored by subtracting its value at
zero. Each matched inequality must be an equality since their sum is. The shortest-path formula
is measurable on the finite lists. Use zero for the empty list. Anchored $g$-Lipschitz functions
form a compact metrizable space for local uniform convergence by equicontinuity, boundedness on
compact sets and diagonal extraction. Take a weak subsequential limit of the extended laws,
retaining inputs and the matching counting measure on the product of planes with vague
topologies. These coordinates have fixed law. In an almost surely converging representation each
finite pair is approximated by pairs in a fixed bounded set, hence calibrated in the approximants
eventually by $j\to\infty$. This follows by isolating the simple atom in the product space. Local
uniform convergence proves \eqref{eq:cal} simultaneously for all pairs.

Average the resulting law under $T_z$ for $z$ uniform in $[-j,j]^2$. The original marginal stays
fixed and \eqref{eq:cal} is preserved. Take a further weak limit as before. Each fixed
translation changes these averages on bounded tests by at most the test bound times the relative
area of the symmetric difference of the averaging squares, tending to zero. The action is
continuous for fixed $z$, so the limit is stationary and still satisfies \eqref{eq:cal}.
\end{proof}

\subsection{Macroscopic slope and equality directions}\label{sec:slope}

\begin{lemma}[Slope of a stationary potential]\label{lem:slope}
For any stationary extension with an anchored $g$-Lipschitz potential with stationary increments
there is an invariant random vector $a$ with dual norm $g^*(a)=\sup_{g(x)\le1} a\cdot x\le1$ such
that, writing $v(x)=f(x)-a\cdot x$,
\begin{equation}\label{eq:slope}
 \begin{aligned}
 \E|v(mk)/m|^2&\longrightarrow0
     &&(k\in\Z^2,\ m\to\infty\text{ through integers}),\\
 s^{-1}\sup_{[-3s,3s]^2}|v|&\longrightarrow0
     &&\text{in probability as }s\to\infty .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Indeed $f(mk)/m$ is the average of $f(k)\circ T_{jk}$ for $0\le j<m$. These averages converge in
$L^2$. For the unitary shift $U$ on $L^2$, the orthogonal complement of the closure of the range
of $I-U$ consists of fixed vectors, and averages on the range tend to zero by telescoping. The
averaging operators have norm at most one, extending convergence to the closure. Write $a(k)$ for
the limit. Each fixed shift by $z$ changes the average by at most $2g(z)/m$, so the limit is
invariant almost surely for each such shift. The increment identity
\[
 f(m(k+l))=f(mk)+f(ml)\circ T_{mk}
\]
gives additivity in $L^2$ after division by $m$, since $a(l)$ is fixed by all integer shifts and
translations preserve the error norm. On the countable lattice this yields $a(k)=a\cdot k$
simultaneously. The bound $|a\cdot k|\le g(k)$ extends by homogeneity and continuity. For the
uniform statement, take $m=\lfloor s/J\rfloor$ with $J$ a fixed positive integer. The finitely
many $mk$ with $\|k\|_\infty\le4J$ approximate every point in the indicated square within $2s/J$
for all sufficiently large $s$. Use the first assertion and the $2c_g$ Euclidean Lipschitz bound
for $v$, then send $J$ to infinity. Along a deterministic sequence $s_i\to\infty$ the second
convergence holds almost surely, by choosing error thresholds $1/i$ with probabilities below
$2^{-i}$.
\end{proof}

We may include $a$ in the records as a coordinate fixed by translations. Almost sure invariance
for each fixed translation makes this a stationary extension. In particular the random
translations of Section~\ref{sec:parallel} apply to vectors measurable in $a$.

On $E=\{g^*(a)=1\}$ choose $d_a$ with $g(d_a)=a\cdot d_a=1$, and take zero off $E$. For a general
norm, on $E$ choose the vector of least Euclidean length among the maximizers of $a\cdot x$ on
$g(x)\le1$. This selection on $E$ is measurable. Indeed for each positive integer $j$ the
maximizer of $a\cdot x-|x|^2/j$ on that ball is unique by strict concavity and continuous in $a$
by compactness. Every accumulation point as $j\to\infty$ maximizes $a\cdot x$ and has length at
most that of any such maximizer, by the optimizing inequality. Strict convexity of $|x|^2$ gives
uniqueness of the least-length choice. For a strictly convex norm the original face already
consists of one point.

For each fixed $x$, stationarity of increments and invariance of $a$ give
\[
 \E[f(x)\mid a]=a\cdot x .
\]
For integer $x$ test the averages above against bounded functions of $a$. For rational $x$
telescope up to an integer multiple, and extend by continuity in $L^1$. Thus for any fixed $y$
and $t\ge0$, approximating $td_a$ by bounded simple functions of $a$ and using the Lipschitz
bound gives
\[
 \E\big[\ind_E\{t-f(y+td_a)+f(y)\}\big]=0.
\]
The integrand is nonnegative. Taking countably many rational $y,t$ and using continuity gives
$f(y+td_a)=f(y)+t$ for all $y$ and $t\ge0$ on $E$ almost surely. By shifting $y$ this holds for
all real $t$. For any calibrated pair $(r,b)$ and $t>0$ on $E$,
\[
 g(r-b)+t=f(r+td_a)-f(b)\le g(r-b+td_a)\le g(r-b)+t .
\]

\subsection{Strict convexity and local finiteness}\label{sec:partial}

Call a piece \emph{calibrated} if for all $x,y$ in order along its red-to-blue direction $w$ one
has $f(x)-f(y)=g(y-x)$. For a segment \eqref{eq:cal} implies this property by adding the
Lipschitz inequalities on complementary subsegments.

\begin{lemma}[Consequences of strict convexity]\label{lem:strict}
Suppose $g$ is strictly convex. In a stationary calibrated partial matching of the Poisson inputs
there are almost surely no pairs on $E=\{g^*(a)=1\}$. Every calibrated infinite piece satisfies
\begin{equation}\label{eq:direction}
 -a\cdot w=g(w),\qquad g^*(a)=1,\qquad w=-d_a/|d_a| .
\end{equation}
In particular the drawing of any stationary $g$-minimal partial matching is locally finite, in
the sense that every compact set meets only finitely many of its segments.
\end{lemma}

\begin{proof}
On $E$, equality in the triangle inequality at the end of Section~\ref{sec:slope} forces every
$r-b$ to be a positive multiple of $d_a$. Almost surely no disjoint input pairs are parallel, so
there is at most one pair on $E$. In fact there are none. Expected counts of red origins on $E$
in integer translates of $Q$ are equal by invariance, and their sum is at most one.

An infinite piece contains, for some $x$, either $x+tw$ for all $t\ge0$ or $x-tw$ for all
$t\ge0$. Use the corresponding equality with $t=s_i$ in the almost sure uniform statement
\eqref{eq:slope}, which covers both points for all large $i$. Division by $s_i$ gives the first
identity in either direction. Duality and uniqueness give the other two. Uniformity permits
random $x,w$ and the conclusion holds for every such piece on the same event.

In a stationary $g$-minimal partial matching almost surely no compact set meets infinitely many
matched segments. Otherwise distinct segments hitting a common integer disk have a subsequential
limit with both endpoints escaping by input local finiteness. This line is calibrated by
continuity of $f$ on each bounded subsegment. Equation \eqref{eq:direction} forces $E$, on which
there are no pairs. This proves local finiteness even with unused points.
\end{proof}

For Euclidean length the deterministic geometric argument in the proof of Holroyd's Theorem~4
\cite{holroyd} already gives local finiteness for partial matchings in general position. The
slope argument also specifies the orientation of any calibrated limit at infinity.

\subsection{Saturation for a perfect matching}\label{sec:saturation}

\begin{lemma}[Correlation with the discrepancy]\label{lem:correlation}
Let $g$ be any norm. For independent unit Poisson inputs put $D=R-B$. For every anchored
$g$-Lipschitz field jointly stationary under the increment action with the inputs, we have
\begin{equation}\label{eq:correlation}
 \E\left|\int_{Q_s} f\,dD\right|=o(s^2\sqrt{\log s})\qquad(s\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
There is no independence assumption on the field. The linear part $a\cdot x$ contributes
$O_g(s^2)$ in mean absolute value, because $|a|\le c_g$ and each coordinate integral against $D$
has variance $2s^4/3$. For the remainder $v=f-a\cdot x$, fix an integer $L\ge1$ and put
\[
 v_L(x)=L^{-2}\int_{[0,L]^2}v(x+y)\,dy,\qquad
 b_L=\max_{i=1,2}\E|v(Le_i)/L|^2
\]
with $e_i$ the coordinate vectors. The replacement of $v$ by $v_L$ costs at most $2\sqrt2 c_gL$
per atom and $b_L\to0$ by \eqref{eq:slope}. Differentiating the moving endpoints gives
\[
 \partial_i v_L(x)=\frac1L\int_0^L
 \frac{v(x+t e_{3-i}+Le_i)-v(x+t e_{3-i})}{L}\,dt .
\]
By Jensen and stationarity of increments, $\E|\partial_i v_L(x)|^2\le b_L$. On $Q_s$ for $s\ge L$
we have $\sup|v_L|\le 4\sqrt2 c_gs$ and its Lipschitz constant is at most $2c_g$ in Euclidean
distance. Apply \eqref{eq:fields} to $v_L$ on this square. The approximation error on the finest
cells and the contribution of the constant density are $O_g(s^2)$ in mean absolute value, the
latter since $\E|D(Q_s)|\le\sqrt2 s$. By \eqref{eq:energy} and Cauchy--Schwarz in space and
probability the remaining terms together cost at most
\[
 \left(\E\int_{Q_s}|\nabla v_L|^2\right)^{1/2}
 \left(\E\int_{Q_s}\left|\sum_j V_j\right|^2\right)^{1/2}
 \le K s^2\sqrt{b_L(1+\log s)}.
\]

After division by $s^2\sqrt{\log s}$ take $s\to\infty$ with $L$ fixed and then $L\to\infty$. This
proves \eqref{eq:correlation}.
\end{proof}

\begin{proposition}[Saturation]\label{prop:saturation}
If a stationary potential calibrates a perfect matching of two independent unit Poisson
processes, its slope satisfies $g^*(a)=1$ almost surely.
\end{proposition}

\begin{proof}
Write $D=R-B$. On $Q_s$ the trace $t_s=f|_{\partial Q_s}$ is random and may depend on $D$.
Nevertheless
\begin{equation}\label{eq:attaintrace}
 \int_{Q_s} f\,dD=Z_{t_s}(D|_{Q_s}).
\end{equation}
In fact any test with the same trace can be pasted to $f$ outside the square with the global
Lipschitz bound, by subdividing straight segments. For every pair the change in its red minus
blue potential difference is nonpositive by \eqref{eq:cal}. Only finitely many pairs have an
endpoint in the square, and perfection accounts for every atom of $D$ there. Summing proves
\eqref{eq:attaintrace}, with no integrability assumption on pair lengths.

For a \emph{deterministic} trace $t$ let $z_s(t)=\E Z_t(D|_{Q_s})$. It is nonnegative, by
evaluating any deterministic extension against the centered noise. If for some $0<\epsilon<1$ and
vector $a'$ one has
\begin{equation}\label{eq:slack}
 g^*(a')\le1-\epsilon,\qquad
 \sup_{x\in\partial Q_s}|t(x)-a'\cdot x|\le \epsilon m_gs/4 ,
\end{equation}
then for $s\ge2$,
\begin{equation}\label{eq:center}
 z_s(t)\ge\epsilon(s/2)^2D_g(s/2).
\end{equation}
Prescribe the affine function $a'\cdot x$ on the central closed square $[s/4,3s/4]^2$ and $t$ on
the outer boundary. For a point $x$ on that boundary and $y$ in the central square, the
difference is at most $(1-\epsilon)g(x-y)+\epsilon m_gs/4\le g(x-y)$. Thus the prescribed
function $p$ on the union $A$ of the two sets has the deterministic $g$-Lipschitz extension
$x\mapsto\inf_{y\in A}(p(y)+g(x-y))$. On the central square add $\epsilon$ times any maximizing
zero-trace $g$-Lipschitz test there. The inner bound is at most $(1-\epsilon)+\epsilon=1$, and
the outer part is unchanged, so pasting is valid. The deterministic extension has mean pairing
zero. Taking the supremum of the added term and then expectation gives \eqref{eq:center}.

If the slope were interior with positive probability, some fixed $0<\epsilon<1$ would satisfy
$\Prob(g^*(a)\le1-\epsilon)>0$. By \eqref{eq:slope}, with probability at least a constant $p>0$
for all sufficiently large $s$, the actual trace satisfies \eqref{eq:slack} with $a'=a$. Equation
\eqref{eq:center} is an inequality for the deterministic mean function at every such trace. We
use its value at $t_s$ without conditioning the inputs on that trace. By \eqref{eq:centered},
\eqref{eq:attaintrace}, \eqref{eq:center} and \eqref{eq:order},
\[
\begin{aligned}
 \E\int_{Q_s} f\,dD
 &\ge \E z_s(t_s)-K_gs^2\\
 &\ge p\epsilon(s/2)^2D_g(s/2)-K_gs^2
 \ge c\,s^2\sqrt{\log s}
\end{aligned}
\]
for all sufficiently large $s$ and some $c>0$. This contradicts \eqref{eq:correlation}. Thus
$g^*(a)=1$ almost surely.
\end{proof}

For strictly convex $g$, Lemma~\ref{lem:strict} excludes every pair on this event. This proves
nonexistence of a stationary minimal perfect law in that case. For a norm with flat sides we
still need to obtain one functional common to all the pairs.

\subsection{Rigidity in the transverse coordinate}\label{sec:rigidity}

\begin{proof}[Proof of the necessity in Theorem~\ref{th:face}]
Take the stationary calibration from Section~\ref{sec:potential}. By
Proposition~\ref{prop:saturation} the slope $a$ has $g^*(a)=1$. Let $d=d_a/|d_a|$, $e=d^\perp$,
$c=g(d)$. Saturation in Section~\ref{sec:slope} gives, in these orthonormal coordinates,
\[
 f(xd+ye)=cx+\varphi(y),\qquad \varphi(y)=f(ye).
\]
In particular $H_0=(a,f)$ is fixed by the increment action along $d$. The data $H_0$ are
independent of the two Poisson inputs. Indeed $a$ is invariant and thus independent of the inputs
by Section~\ref{sec:parallel}. Average input tests over disjoint windows translated along $d$ as
in Section~\ref{sec:trace}. The shifts preserve the joint law and fix $H_0$, and the averages
converge to the input mean in $L^2$. The conditional law given $H_0$ is stationary along $d$ by
the rational-shift and continuity argument of Section~\ref{sec:recovery}. Only integer shifts
along $d$ are needed below.

Define the two finite numbers
\[
 q_+=\inf_{t\in\R}\{g(td+e)-ct\},\qquad
 q_-=\sup_{t\in\R}\{ct-g(td-e)\}.
\]
Finiteness follows from the dual inequality with $a$ and evaluation at $t=0$. Every secant slope
of $\varphi$ belongs to $[q_-,q_+]$. For heights $y<y+h$, apply the Lipschitz bound to
differences $h(td+e)$ and $h(td-e)$ for arbitrary $t$, using the two possible orders of the
heights. If $q_-=q_+$ then $\varphi$ is affine.

Consider $q_-<q_+$. Almost surely given $H_0$ the heights of all input points are distinct. If a
red height exceeds its partner's by $h>0$, write $r-b=h(td+e)$. By calibration the secant slope
equals $g(td+e)-ct$, hence equals $q_+$. When the blue is higher the slope equals $q_-$. An
extreme secant slope forces that slope over the entire interval, by subdivision and the two
bounds on slopes.

For each sign let the open set of heights where $\varphi$ is locally affine of slope $q_\pm$ be
decomposed into its interval components. The two open sets are disjoint. They can be recovered
from rational subintervals by testing the affine identity on dense rational sets. Almost surely
no input height is a finite endpoint of any component, by independence of the inputs from $H_0$.
Thus both endpoints of each pair project into the same component, since the open interval between
them has one of the two slopes. All pairs in a given component have the same strict order of the
two heights.

No nonempty component can have a finite endpoint. To see this, work conditionally on $H_0$ and
let $J$ be the part of such a component between its finite endpoint and any rational cut in its
interior. In the longitudinal interval $[0,1)$ the expected numbers of red and blue points of
heights in $J$ are both $|J|<\infty$. Let $L_{ij}$ count pairs with both heights in $J$ and with
longitudinal coordinates of red and blue in $[i,i+1)$ and $[j,j+1)$, respectively. Writing $\E_0$
for conditional expectation given $H_0$, integer stationarity and Tonelli give
\[
 \E_0\sum_{j\in\Z}L_{0j}
 =\sum_{j\in\Z}\E_0 L_{-j,0}
 =\E_0\sum_{i\in\Z}L_{i0}.
\]
Subtraction and perfection now equate the expected counts of pairs leaving and entering $J$,
rooted at the endpoint in $J$ in the unit cell. One vanishes by the strict common order and
confinement to the component. Hence both vanish. By integer shifts and countably many cuts and
components, no pair can straddle a rational cut in any component with a finite endpoint. But
every pair in it must straddle some such cut. Almost surely each nonempty component contains
input heights, by the conditional Poisson law on an infinite strip. This proves the
impossibility.

There are pairs almost surely, so in the unequal-slope case one component must be the whole line.
In either case $f$ is linear since $f(0)=0$. Its coefficient is $a$ by \eqref{eq:slope}, proving
\eqref{eq:face}. The exposed face $\{v:g(v)=1,\ a\cdot v=1\}$ contains two distinct points by
general position and perfection, hence the segment joining them.
\end{proof}

\subsection{A matching inside a cone}\label{sec:cone}

\begin{proof}[Proof of the converse and existence in Theorem~\ref{th:face}]
If \eqref{eq:face} holds, summing $g(r-b')\ge a\cdot(r-b')$ over any finite reassignment proves
minimality, since the sum of the linear terms is unchanged.

Choose a supporting functional $a$ at an interior point relative to a nondegenerate boundary
segment of the unit ball. Normalize it by $g^*(a)=1$. By linearity it supports the whole segment.
The cone $K=\{v:g(v)=a\cdot v\}$ has nonempty interior, since the two endpoints lie on the line
$a\cdot v=1$ and are linearly independent. We construct a perfect matching with every $r-b$ in
$K$.

We adapt the enumeration of displacements in the invariant transport construction of Holroyd and
Peres \cite[Theorem 17]{hp}. Here we use only offsets for which the entire difference of the two
cells lies in the cone. Mixing of the input will suffice to exhaust both colours.

Use unit cells $i+Q$, $i\in\Z^2$, at first with no random offset. Enumerate without repetition
the integer vectors $z$ with $z+[-1,1]^2\subset K$. They include a sequence with $|z|\to\infty$,
by rounding large multiples of an interior vector. At step $z$ pair as many currently unused reds
in cell $i$ to currently unused blues in cell $i-z$ as possible, in coordinate order,
simultaneously for all $i$. For a given colour the cell correspondences are one-to-one. The
countable union of these matchings is a measurable function of the independent cell data,
equivariant under integer translations. It satisfies \eqref{eq:face}.

The expected residual counts per cell of the two colours are equal, by summing expected matched
counts according to the partner cell as above, now over $\Z^2$. If this common value were
positive, each colour would have positive probability of an unused point in cell zero. The two
events for red in cell zero and blue in cell $-z$ have joint probability tending to the product
of those positive probabilities as $|z|\to\infty$. Indeed each event at zero is approximable in
probability by events on finitely many cells, by the generating cylinder algebra, and
sufficiently separated approximations are independent. Yet for every enumerated $z$ the two
residual events are disjoint, since that step exhausted at least one of the two lists. This
proves perfection by countable exhaustion. Finally translate everything by an independent uniform
vector in $Q$. Reduction of the offset modulo the integer lattice and integer stationarity give
full stationarity with the original input law. All displacements $r-b$ belong to $K$ by the
choice of the offsets.
\end{proof}

\section{Escape of short edges and alignment of long edges}\label{sec:escape}

Fix a strictly convex norm $g$. We prove Theorem~\ref{th:escape} and
Corollary~\ref{cor:finiteescape}. There are two ways to extract information from optimality. A
saving on finitely many surviving pairs persists in a neighbourhood of the limiting
configuration. An additive cost estimate has a further consequence, since the total slack in a
finite assignment duality can be distributed along the edges of the original matching.

\subsection{Local savings in a noncrossing limit}\label{sec:savings}

\begin{proof}[Proof of Theorem~\ref{th:escape}, part 1]
Assume noncrossing and \eqref{eq:local}. Suppose a positive bounded-length intensity survives
along a subsequence. Extract the coupled limit of Section~\ref{sec:geometry} with positive
finite-pair intensity $\nu_f(\R^2)>0$. All its finite pairs together are $g$-minimal almost
surely. Indeed a strict improvement with endpoints interior to $[-b,b]^2$ and saving greater than
$\eta$ persists eventually in the approximating matchings by convergence of the corresponding
finite pairs and continuity of costs. Fatou and \eqref{eq:local} give probability zero. Integer
$b$ and positive rational $\eta$ exhaust all improvements. The finite pairs are a stationary
partial matching, hence locally finite as a drawing by Lemma~\ref{lem:strict}.

If $\Prob(E_0)>0$, conditioning as in Section~\ref{sec:recovery} gives a stationary $g$-minimal
perfect plane law, contradicting Theorem~\ref{th:face}. Otherwise $\Prob(E_{\mathrm{gap}})>0$. On
$E_{\mathrm{gap}}$ the strip selected in Section~\ref{sec:recovery} has a perfect horizontally
stationary matching after mapping to the unit strip. Local finiteness of the limiting plane
drawing of finite pairs gives a finite count on the \emph{full} section at zero, since its
preimage lies in a compact segment of length $W$. Local finiteness holds for all compacts on a
single event by integer disk exhaustion, so this remains true after conditioning on
$E_{\mathrm{gap}}$. This contradicts Lemma~\ref{lem:strip}. The affine map is used only for the
input law and section counts. Stacking independent strips would not by itself preserve minimality
under permutations across strips.

Thus $\nu_n(B_A)\to0$ for every fixed $A>0$. Equation \eqref{eq:disk} and monotonicity in $\rho$
force $\limsup_n\Prob(N_\rho\le k)=0$ for each fixed $\rho>0$ and integer $k\ge0$. The angular
criterion in Theorem~\ref{th:recovery} gives $\E V_\rho\to0$.
\end{proof}

\begin{remark}[Why noncrossing enters part 1]
There is a stationary counterexample to the implication from \eqref{eq:local} alone when
crossings are allowed. Use Euclidean distance. Group unit cells into $n$ by $n$ blocks and choose
the common offset uniformly modulo the block lattice. In each unit cell with both colours in the
central disk of radius $1/10$, join one point of each colour there, breaking ties by coordinate
order. The intensity of these pairs is $(1-e^{-\pi/100})^2$, and their lengths are at most $1/5$.
Permuting their partners cannot save any cost, since a changed pair has length at least $4/5$.

For each block, match the remaining reds to the remaining blues two blocks to its right,
exhausting the shorter list. Each new pair has horizontal span at least $n$. The residual counts
before this step have the same mean for the two colours and variance $O(n^2)$, by the independent
unit cells. Thus the mean red excess over the target list is $O(n)$ in positive part by
Cauchy--Schwarz. This gives $\tau=O(1/n)$ on two unit inputs. The construction is stationary by
the uniform offset. Every fixed box eventually contains only short pairs among the pairs with
both endpoints there. Hence \eqref{eq:local} holds while a positive bounded-length intensity
survives.
\end{remark}

\subsection{Additive optimality with crossings allowed}\label{sec:residual}

Take $0<\tau_n\to0$ and $e_n=C_n(g)-I_g(\delta_n,u_n)\to0$. Ignore finitely many indices so
$0<\tau_n\le10^{-3}$ and $C_n(g)<\infty$. The following argument uses optimal reassignment only
on endpoints of internal pairs, leaving every other pair untouched. It allows arbitrary crossings
in $M_n$.

\paragraph{Loss on subsegments.}
First fix $n$ and a side $b>0$. Tile by $b$-squares with independent uniform offset. In each tile
optimize the assignment between the endpoints of pairs internal to that tile. Choose the
measurable whole-plane potential $f_C$ from \eqref{eq:injection} in tile $C$, using local
coordinates and extending to all of the plane by that formula. Use zero for an empty list.
Differences of this potential transform covariantly under simultaneous translation of the grid
and the inputs. Its value against the signed list is the optimized cost, even when the original
pairs were suboptimal. Each original internal pair has nonnegative residual
\[
 g(b'-r)-f_C(r)+f_C(b') .
\]
Spread this residual along the original segment from $r$ to $b'$ as the Stieltjes measure of the
function
\[
 t\mapsto t\,g(w)+f_C(r+tw)-f_C(r),\qquad
 w=(b'-r)/|b'-r|,\quad 0\le t\le|b'-r|.
\]
This function is continuous, starts at zero and is nondecreasing by the Lipschitz bound.
Endpoints carry no atoms. The mass of any subsegment in order from $x$ to $y$ is exactly
$g(y-x)-f_C(x)+f_C(y)$. The sum of these measures over internal pairs defines a stationary
locally finite random measure $\Lambda_{n,b}$. It is measurable by evaluation on intervals with
rational parameter endpoints and integration along the parametrizations. Only finitely many tiles
meet each compact set.

The total residual in a tile is the original internal cost minus the optimized internal cost.
Indeed, the sum of the signed potential differences depends only on the two lists of used
endpoints, and it equals the optimized cost by \eqref{eq:injection}. The new matching is
stationary with identical used sets and costs integrable by the original finite cost and the
fixed tile diameter. Spread the two internal cost totals separately over their tiles. Their
expected density difference equals the reduction in $C(g)$ since all external pairs remain
unchanged. The same density is the intensity of $\Lambda_{n,b}$ by transporting each internal
residual from its red endpoint either uniformly over the tile or along its own segment. Each
residual is at most twice the edge cost and all these transports are integrable. The optimized
matching has the prescribed intensity and is admissible in the definition of $I_g$, so
\begin{equation}\label{eq:slackcost}
 0\le \E\Lambda_{n,b}(Q)\le e_n,\qquad
 \E\Lambda_{n,b}(B_L)\le \pi L^2e_n\quad(L>0).
\end{equation}
This localization along the segments controls even pairs whose two endpoints are far from the disk.

\paragraph{Choice of the observation scale.}
For a grid of side $b$ with independent uniform offset, the probability that a fixed pair of
displacement $v$ is internal is
\begin{equation}\label{eq:internal}
 p_b(v)=(1-|v_1|/b)_+(1-|v_2|/b)_+ .
\end{equation}
This follows by intersecting the tile with its translate by $-v$.

Put $L_n=\min\{n,(e_n+1/n)^{-1/4}\}$. Then $L_n\to\infty$ and $L_n^2e_n\le\sqrt{e_n+1/n}\to0$.
For fixed $n,L$ the expected count of external pairs hitting $B_L$ is
\begin{equation}\label{eq:external}
 \int(\pi L^2+2L|v|)(1-p_b(v))\,\nu_n(dv)\ \longrightarrow\ 0
 \qquad(b\to\infty),
\end{equation}
by independence of the offset and the area formula for a disk plus a segment, obtained by slicing
as in Lemma~\ref{lem:hits}. The integrable majorant follows from $C_{2,n}\le C_n(g)/m_g<\infty$
for this fixed $n$. Choose deterministic $b_n>2L_n$ so large that \eqref{eq:external} at $L=L_n$
is at most $1/n$ and $4L_n/b_n\le1/n$. The latter bounds the probability that a grid line touches
$B_{L_n}$ by projecting on both coordinates. Thus except on an event of probability at most $2/n$
the disk lies in the interior of the tile containing zero and \emph{all} its hitting segments are
internal to that tile.

\paragraph{A stationary limit of the potentials.}
Let $f_n$ be the whole-plane potential of the tile at zero, anchored by subtracting its value at
zero. Record it together with the records of Section~\ref{sec:pieces}, the indicator of the
exceptional event just described, and $\Lambda_{n,b_n}(B_{L_n})$. The last two variables tend to
zero in probability by \eqref{eq:slackcost} and Markov's inequality. The function coordinate is
compact for local uniform convergence. From any subsequence extract a further coupled, almost
surely converging subsequence of all these coordinates. The limiting function and geometric
records have stationary joint law under the increment action. Indeed for any fixed $z$ the
function selected after applying $T_z$ to the underlying grid and matching agrees with $T_z f_n$
whenever $0,z$ lie in the same tile. This fails with probability at most $(|z_1|+|z_2|)/b_n$,
tending to zero. The grid and matching are jointly stationary. Comparing bounded continuous
tests, the difference between the two expectations is at most twice their supremum norm times
that probability. Continuity of the action passes invariance to the limit. No stationarity of
that auxiliary indicator is needed.

In the coupling the exceptional event indicator is eventually zero and the total observed
residual tends to zero almost surely. Every limiting piece is calibrated by the limiting
function. In fact for any two bounded points in order on a piece, approximate them by points in
order on one actual approximating segment, using parameter convergence. Those points and the
subsegment are inside $B_{L_n}$ eventually. Its nonnegative residual is bounded by the total
observed residual since the tile there uses exactly $f_n$ up to a constant. Local uniform
convergence proves the equality. This deterministic implication holds for all pieces
simultaneously. The same implication is valid in the coupled representation because the bounds on
subsegments are measurable from the recorded data, using dense lists of points along each segment
and continuity in the parameters.

\paragraph{The limiting drawing.}
The limiting use marks are all one by Section~\ref{sec:pieces}, and the inputs are two
independent unit processes. If the event of no infinite piece had positive probability,
conditioning on it would keep these input laws by the independence argument of
Section~\ref{sec:parallel}, and give a stationary calibrated perfect law. This contradicts
Theorem~\ref{th:face}. Hence there is an infinite piece almost surely. By \eqref{eq:direction} we
have $g^*(a)=1$, where $a$ is the invariant slope. All infinite pieces have one and the same
\emph{oriented} direction $w=-d_a/|d_a|$, and there are no finite pairs by
Lemma~\ref{lem:strict}. The threshold convergence of Section~\ref{sec:pieces} gives vanishing
bounded-length intensity. Compactness of pieces meeting $B_\rho$ forces $O_\rho\to0$ along the
coupling. Otherwise extract two pieces with directions separated by a fixed positive distance in
the limit. Bounded convergence gives convergence of expectations, and $|\det(w,w')|\le |w'-w|$
also gives the conclusion for $V_\rho$.

The invariant direction is independent of the inputs by Section~\ref{sec:parallel}. Conditionally
on it, there are almost surely infinitely many red points with $p\cdot w<0$ and
$|p\cdot w^\perp|<\rho/2$, by disjoint unit-length rectangles along this half-strip and
independent Poisson counts. Each is the origin of a distinct forward ray hitting the open disk.
The approximation property of Section~\ref{sec:pieces} forces the hit counts past every fixed
integer along the coupling. Since every subsequence admits such a further subsequence, part 2 of
Theorem~\ref{th:escape} follows.

\subsection{Uniform gaps and local tests}\label{sec:uniform}

If the first uniform assertion of Theorem~\ref{th:escape}, part 3, failed, for each integer
$n\ge1$ choose a noncrossing law with $\tau<1/n$, $\nu(B_A)\ge\alpha$ and
$\Prob\{\Delta_g(M,n)>1/n\}<1/n$. Monotonicity in box and saving threshold gives \eqref{eq:local}
for this sequence, contrary to part 1. For the second uniform assertion, if no common positive
cost gap and cutoff existed even allowing crossings, take a law with $0<\tau<\min(10^{-3},1/n)$,
$\nu(B_A)\ge\alpha$ and cost error below $1/n$ for each $n$. This contradicts part 2. Taking the
smaller cutoff, decreased if necessary to $10^{-3}$, proves part 3.

For any norm, $0<\tau\le10^{-3}$, integer $b\ge1$ and $\eta>0$ we have the direct comparison
\begin{equation}\label{eq:penalty}
 C(g)-I_g(\delta,u)\ge
 \frac{\eta}{4(4b)^2}\,\Prob\{\Delta_g(M,b)>\eta\}.
\end{equation}
For finite cost, use the internal reassignment of Section~\ref{sec:residual} with tile side $4b$.
Independently of the matching, the tile at zero contains $[-b,b]^2$ in its interior with
probability $1/4$ by multiplying the two coordinate probabilities $1/2$. Any subset permutation
extends by the identity. Thus the expected saving of that tile is at least
$\eta\Prob\{\Delta_g(M,b)>\eta\}/4$. Spreading the old and new internal costs over their tiles
gives the bound after division by $(4b)^2$. Infinite cost is immediate. This also supplies an
explicit penalty in terms of the uniform local parameters for the noncrossing case.

For examples of \eqref{eq:local}, use shifted squares of side $s_n\to\infty$ on two unit inputs,
maximizing cardinality and then minimizing total $g$-cost within each. The unused intensity is at
most $1/(\sqrt2s_n)$ by the variance of the difference of the two Poisson counts. Alternatively
take $\delta_n\downarrow0$ positive in Proposition~\ref{prop:surplus} below and minimize the full
red-covering cost in each \emph{selected} square. The preliminary assignment of
Section~\ref{sec:grid} is feasible, so its cost bound persists, and the tails use only
confinement and selection. Both constructions are noncrossing by strict convexity. If $a_n$
denotes base side, with probability at least $1-4b/a_n$ for $a_n>2b$ no base line meets
$[-b,b]^2$. Then every internal pair there belongs to one optimizing tile, and a saving would
contradict its optimality. This remains true for any surviving subset after independent retention
tending to one. Thus both examples lose all bounded-length intensity. Base optimization followed
by merging and uncrossing alone does not establish \eqref{eq:local}. A relative error tending to
zero need not give the additive hypothesis used in \eqref{eq:slackcost} when the optimum
diverges.

\subsection{Finite samples}\label{sec:finiteescape}

\begin{proof}[Proof of Corollary~\ref{cor:finiteescape}]
Dilate by $S=\sqrt N$ and tile the plane by independent copies with a uniform offset, preserving
the orientation of the square. Use local coordinates for any matching rule with independent extra
randomness. The inputs are now binomial within each tile. In a bounded window, with probability
tending to one the window lies in a single tile, since the probability of a grid line through a
containing disk of radius $L$ is at most $4L/S$. Given such an offset, in the window of area $V$
the two counts are independent binomials with trial numbers $N,N+M$ and probability $V/N$. Their
generating functions converge to those of independent Poisson variables of mean $V$, and
conditional locations are independent uniform. On any window, including those meeting grid lines,
conditional count means are bounded by $2V$ per colour and variances by the same bound, by
summing independent binomials over tile portions. These uniform second moments yield tightness
and convergence of the local marginals to the independent unit Poisson laws of
Section~\ref{sec:pieces}. The unused intensities are $k/N$ and $(M+k)/N$ by offset averaging, so
all limiting use marks are one.

Use the actual tiling for the potentials of Section~\ref{sec:residual}. Every segment is
internal. The total residual in each tile equals its actual cost minus the minimum between its
used endpoints. This is at most the actual cost minus the optimum at prescribed cardinality on
all points of that tile. After dilation and division by area the expected residual intensity
$e'_N$ is at most $S\,o(\sqrt N)/N=o(1)$. Choose $L_N=\min\{N^{1/4},(e'_N+1/N)^{-1/4}\}$. Then
$L_N\to\infty$, $L_N/S\to0$ and $L_N^2e'_N\to0$. Equation \eqref{eq:slackcost} holds with this
intensity by offset averaging, and the only bad event needed is a grid line meeting the disk. The
anchored potential at zero therefore has a jointly stationary subsequential limit under the
increment action, since translation by a fixed vector changes the selected tile with probability
tending to zero. The vanishing residual calibrates every limiting piece. The saturation and
direction arguments of Section~\ref{sec:residual} now apply. They require the independent unit
Poisson inputs only in the limit. The bounded-length intensity is exactly the expected fraction
per tile by stationarity. The tile at zero samples a uniform independent centre, and for fixed
radius $\rho$ the probability of seeing a different tile is at most $4\rho/S$. This transfers the
count probabilities and the bounded angular statistic to the original sample.
\end{proof}

\section{Construction and attainment at prescribed intensity}\label{sec:cost}

We turn to Theorem~\ref{th:stationary}. A square of side $x$ has count fluctuations of order $x$.
A surplus of intensity $\tau$ contributes $\tau x^2$ points in expectation, so these quantities
agree at $x=1/\tau$. The estimates below first compare the cost at this scale to the two
Lipschitz suprema. Section~\ref{sec:comparison} then passes to the balanced square and torus.

\subsection{A stationary partition for excess supply}\label{sec:grid}

Holroyd \cite[Theorem 1(iii)]{holroyd} established stationary noncrossing coverage of the
lower-intensity colour. Here we give a construction with quantitative bounds on the mean distance
and on two tails.

\begin{proposition}[Covering every red]\label{prop:surplus}
For $0<\delta\le1$ there is a stationary noncrossing matching covering every red with
$\E X\le K\sqrt{1+\log(1/\delta)}$ for an absolute $K$. With $A=2^{\lceil\log_2(1/\delta)\rceil}$
and $s_j=2^jA$, for all integers $j\ge0$ this construction satisfies
\[
 \begin{aligned}
 \Prob(X>\sqrt2 s_j)&\le2\sqrt2\sum_{k>j}e^{-4^k/48},\\
 \Prob(H>27s_j^2)&\le16\sum_{k>j}e^{-4^k/24}+e^{-9s_j^2},\\
 \E H&\le1+\sqrt2\,\E X .
 \end{aligned}
\]
\end{proposition}

\begin{proof}
We carry out the matching step for an arbitrary norm $g$, since we shall use the same
construction at prescribed intensity. Write $D=R-B$.

Take any base side $A\ge1$ with $\delta A\ge1/2$ and $s_j=2^jA$. Use an independent nested grid
of half-open squares with initial offset uniform on $[0,A)^2$, each new offset adding $s_j$ times
an independent uniform vector in $\{0,1\}^2$. Up to any finite level the largest offset
determines all lower ones by reduction modulo their sides and is uniform modulo its own side.
This proves stationarity. No point lies on a grid line almost surely.

A square $C$ of side $h$ is deficient if $D(C)>0$. For $t=\tfrac12\log(1+\delta)$ the Poisson
generating functions give, conditionally on the grid,
\begin{equation}\label{eq:deficit}
\begin{aligned}
 \Prob(D(C)>0)&\le\E e^{tD(C)}
 =e^{-h^2(\sqrt{1+\delta}-1)^2}\le e^{-\delta^2 h^2/6},\\
 \E D(C)_+&\le\sqrt3\,h\,e^{-\delta^2 h^2/12}.
\end{aligned}
\end{equation}

Use $(1+\sqrt2)^2<6$ for the first bound. For the second use $D_+\le|D-\E D|\ind_{\{D>0\}}$,
variance at most $3h^2$ and Cauchy--Schwarz.

Mark each square at level $k\ge1$ that has a deficient child. Its marking probability is at most
$4e^{-\delta^2s_k^2/24}$. These bounds are summable along every base-square ancestor chain.
Almost surely each of the countably many chains has only finitely many marks by Borel--Cantelli.
Select maximal marked squares and remaining base squares with no marked ancestor. Nestedness
gives a partition. Any deficient selected square would mark its parent, an impossibility.
Selection is measurable by countably many tests and commutes with translations. Every bounded set
meets finitely many selected squares because it meets finitely many base squares.

In every selected square first match with maximum cardinality in each constituent base cell with
minimum $g$-cost. At each higher level within that square match as many remaining opposite
colours as possible within each parent, using coordinate order. After the base step the residual
counts are $D(C)_+,(-D(C))_+$. At each merge the difference of the summed residual counts is the
parent imbalance, and exhausting one colour proves the same formula by induction. At the selected
square all reds are covered.

\paragraph{Uncrossing.}
At any crossing swap the blue partners. For crossing point $x$,
\[
 \sum_{i=1}^2 g(b_{3-i}-r_i)
 \le\sum_{i=1}^2[g(x-r_i)+g(b_{3-i}-x)]
 =\sum_{i=1}^2 g(b_i-r_i).
\]
This holds for every norm, strictly for strictly convex norms since both broken paths bend.
Strict Euclidean decrease and finiteness of assignments ensure termination. Choose the first
crossing pair by coordinate order at every step. The result is measurable and covariant. General
position rules out other intersections. Convexity keeps the segments in disjoint square interiors
almost surely.

\paragraph{Mean cost.}
Write $P_g(A,\delta)$ for the least expected base cost among maximum-cardinality matchings
divided by $A^2$. The resulting stationary cost satisfies
\begin{equation}\label{eq:merge}
 C(g)\le P_g(A,\delta)+2\sqrt6\,c_g\sum_{j\ge0}e^{-\delta^2s_j^2/12}.
\end{equation}
Spread preliminary base edge charges from red endpoints uniformly over their base cells. Expected
density equals $P_g(A,\delta)$ by conditioning on the independent grid. For edges created by
merging children of side $h=s_j$, spread charges over the parent. Each costs at most
$2\sqrt2 c_gh$ and the number is at most the sum of the four child red excesses, including zero
edges if the parent is never processed. Dropping the processing indicator in this upper bound,
applying \eqref{eq:deficit} and dividing by $4h^2$ gives the corresponding summand. Fixed-level
transports are integrable by the fixed diameter bound. Sum by Tonelli. To compare final and
preliminary costs spread each over the \emph{selected} square separately by level of that square.
The final total there is at most the preliminary one. Each fixed-level comparison is integrable
by the diameter bound, so the transport identity and summation give \eqref{eq:merge}. Its series
is bounded by an absolute constant when $\delta A\ge1/2$, by comparison with
$\sum_{j\ge0}e^{-4^j/48}$.

For $g=|\cdot|$ and the specified dyadic choice of $A$, \eqref{eq:moments} gives
$P_g(A,\delta)\le\sqrt{20(1+\log A)}$, proving the mean bound since $A\le2/\delta$.

\paragraph{Tails.}
For this choice $\delta A\ge1$. Selection of a level-$k$ square for $k\ge1$ requires marking, of
probability at most $4e^{-4^k/24}$. A length exceeding $\sqrt2 s_j$ requires a selected level
$k>j$. Spread a unit from each red of such a selected level over its square. At a fixed receiving
point the expected density for level $k$, conditional only on the grid, is bounded by
\[
 s_k^{-2}(\E R(Q_{s_k})^2)^{1/2}\,2e^{-4^k/48}
 \le2\sqrt2 e^{-4^k/48}
\]
by Cauchy--Schwarz and $s_k\ge1$. Since $\lambda=1$, summation gives the distance bound.

The closed observation square intersects at most four base cells almost surely by $A\ge1$ and the
continuous offset. The union bound on their possible marked ancestors above $j$ gives
$16\sum_{k>j}e^{-4^k/24}$. On the complement each hitting edge has its red endpoint in
$[-s_j,1+s_j]^2$, of area at most $9s_j^2$. Its unconditional red count $N$ satisfies
\[
 \Prob(N>27s_j^2)\le\exp\{[9(\exp(1)-1)-27]s_j^2\}\le e^{-9s_j^2}
\]
by the exponential moment at one. This proves the claimed count tail.

The assertion about the mean of $H$ follows from \eqref{eq:hits}.
\end{proof}

For $t\ge\sqrt2 A$ choose the largest $j$ with $\sqrt2 s_j\le t$. Then $\delta^2t^2<32\cdot4^j$.
The first term of the distance series is $e^{-4^j/12}$ before the prefactor, and successive
ratios are at most $e^{-1/4}$. Hence $\Prob(X>t)\le K'e^{-\delta^2t^2/384}$. Every red-covering
scheme has $\Prob(X>t)\ge e^{-\pi(1+\delta)t^2}$ for $t\ge0$ by counting reds in $Q$ with no blue
within $t$, conditioning on reds. These exponents leave a gap in their dependence on $\delta$.

\subsection{Surplus and omissions on the same scale}\label{sec:augment}

The central estimate for a prescribed intensity is the following inequality, valid for
$0<\tau\le1$ and every $x\ge1/\tau$.
\begin{equation}\label{eq:auxcost}
 D_g(x)-c_g\tau x\le I_g(\delta,u)
 \le F_g(x)+\sqrt2 c_g\left(\tau x+\frac{3}{\tau x}\right).
\end{equation}
The lower bound follows from \eqref{eq:paste}. For the upper bound we use the preceding
construction with extra points that can be discarded after matching.

Superpose independent temporary blues of intensity $u$ on the actual blues. The augmented process
is independent of the reds and Poisson of intensity $1+\tau$, by multiplication of the generating
functions on disjoint sets. Use Section~\ref{sec:grid} with surplus $\tau$ and any base side
$x\ge1$ with $\tau x\ge1$. Splitting off intensity $\tau$ as in Section~\ref{sec:transport} and
using \eqref{eq:injection} shows
\[
 P_g(x,\tau)\le F_g(x)+\sqrt2 c_g \tau x .
\]
Indeed the additional points have expected count $\tau x^2$ per base square and every anchored
function has amplitude at most $\sqrt2 c_g x$. For the augmented red minus blue count $Z$ in a
side-$h$ square, the mean is $-\tau h^2$ and the variance is at most $3h^2$. The inequality
$z_+\le(z+b)^2/(4b)$ for $b>0$ follows for $z\ge0$ by expanding $(z-b)^2\ge0$, and holds
trivially for $z<0$. With $b=\tau h^2$ it gives $\E Z_+\le3/(4\tau)$.

The merge of children of side $h$ costs at most $2\sqrt2 c_gh$ per edge. As in the proof of
\eqref{eq:merge}, its expected contribution per area is at most $2\sqrt2 c_g\,\E Z_+/h$, after
dropping the processing restriction. Summing over $h=2^i x$, $i\ge0$, therefore adds at most
\[
  2\sqrt2 c_g\frac{3}{4\tau}\sum_{i\ge0}\frac{1}{2^ix}
  =\frac{3\sqrt2 c_g}{\tau x}
\]
per unit area. Every red is covered. On deleting all pairs using temporary blues, at most
intensity $u$ is lost, by equality of the two endpoint intensities of the deleted pairs. From the
remaining intensity $\lambda'\ge1-u$ retain edges independently with probability $(1-u)/\lambda'$
using fresh red marks, taking the empty matching if $u=1$. Both steps preserve stationarity and
noncrossing and can only reduce cost. This proves \eqref{eq:auxcost}.

In particular, at $s=1/\tau$ we have
\begin{equation}\label{eq:interval}
 D_g(s)-c_g\le I_g(\delta,u)\le F_g(s)+4\sqrt2\,c_g.
\end{equation}

For $0<\tau\le10^{-3}$, equations \eqref{eq:order} and \eqref{eq:hits}, together with
$1-u\ge999/1000$, give the asserted upper orders in Theorem~\ref{th:stationary}. For a lower
bound uniform down to the smallest scales let $n$ be largest with $4^n\le1/(1000\tau)$. Then
$K=n+1\ge1$ and
\[
 1+\log(1/\tau)<1+\log1000+K\log4
 \le (1+\log1000+\log4)K.
\]
Apply \eqref{eq:truncated}, $C_2\ge J_{4^n}$ and \eqref{eq:hits}.

For $\delta=0$, a uniformly shifted tiling of side $x=1/u$, $0<u\le1$, gives a further bound
$I_g(0,1/x)\le F_g(x)$. In each tile use a minimum-$g$ maximum-cardinality matching and uncross
as in Section~\ref{sec:grid}. Section~\ref{sec:dual} bounds the cost by the free supremum.
Symmetry and variance give $\E(R(Q_x)-B(Q_x))_+\le x/\sqrt2$, so the unused intensity is at most
$1/(\sqrt2 x)$. Thin to the desired intensity as above. All lengths are at most $\sqrt2/u$. If an
upper bound on the unused intensity is imposed in place of equality, the same near-full orders
hold since the lower estimate at the chosen scale applies to every smaller actual unused
intensity.

\subsection{Compactness at bounded mean cost}\label{sec:tight}

The use of displacement marks and tightness from mean length for stationary matching appear in
B{\l}aszczyszyn and Hirsch \cite[Section 2.3.2 and Theorems 2.1--2.2 of the preprint]{bh}. See
also Holroyd \cite{holroyd} for compactness and local changes in perfect matching. Here we
preserve an equality constraint on the matched intensity. We first explain what a moment bound
adds to the compactness in Section~\ref{sec:pieces}.

Fix the input intensities. Let stationary partial matchings, possibly crossing, have
$\lambda_i\to\lambda_*$ and $\sup_i C_{2,i}\le K_*<\infty$. Use the subsequence coupling of
Section~\ref{sec:pieces}. Used counts of each colour in $Q$ converge almost surely, and are
uniformly integrable by domination by the corresponding Poisson counts with fixed second moments.
Each limiting used intensity therefore equals $\lambda_*$. For fixed $A>0$,
\[
 0\le\lambda_i-\nu_i(B_A)\le K_*/A.
\]
The bounded-length intensity converges by Section~\ref{sec:pieces}. The same intensity measured
at blue endpoints equals $\nu_i(B_A)$ by the displacement factorization. Sending $A$ through
positive integers to infinity gives equality of finite and used intensities for each colour by
monotone convergence. Zero remaining intensity excludes all ray origins. Thus the finite pairs
have exactly the recorded used points. Complete lines in the auxiliary record have no endpoints
and can be discarded.

For each norm $g$, sums over reds in $Q$ of $g(v)\ind_{\{|v|\le A\}}$ converge in expectation by
bounded weights and the same count bound. Comparison with untruncated costs followed by monotone
convergence gives
\begin{equation}\label{eq:lsc}
 C_{\mathrm{lim}}(g)\le\liminf_i C_i(g)
\end{equation}
along this subsequence. The uniform integrability used here concerns counts only.

\subsection{Simultaneous comparison for every norm}\label{sec:uncross}

\begin{proposition}[Preservation of the used subsets]\label{prop:uncross}
Given a stationary partial matching with $C_2<\infty$, there is a stationary noncrossing partial
matching with the same joint law of inputs and used endpoint subsets, and no larger $C(g)$ for
every norm $g$ simultaneously.
\end{proposition}

\begin{proof}
Offset a grid of side $b$ uniformly and independently modulo $b$, and delete pairs whose
endpoints lie in different tiles. Conditional on the original records a pair of displacement $v$
is retained with probability $p_b(v)$ from \eqref{eq:internal}.

Inside each tile repeatedly swap a crossing pair by Section~\ref{sec:grid}. Each swap weakly
decreases every norm cost, strictly decreases Euclidean cost and preserves the remaining endpoint
sets. To pass from tile totals to intensities spread pre-swap and post-swap red charges
separately over the tile. The fixed diameter bounds their mean and the incoming density
comparison gives
\[
 \lambda_b=\int p_b\,d\nu\to\lambda,\qquad
 C_b(g)\le\int g(v)p_b(v)\,\nu(dv)\le C(g)
\]
by dominated convergence for the first assertion. In each bounded box of area $V$ the expected
number of changed use marks for both colours combined is $2V(\lambda-\lambda_b)$ since only
deletions affect the use marks. Thus on each bounded box the input and used-point records agree
with their originals with probability tending to one.

Let integer $b\to\infty$ and apply Section~\ref{sec:tight}. The matching of finite pairs in the
limit keeps the joint law of the inputs and endpoint subsets by the preceding local agreement. It
is noncrossing by Section~\ref{sec:pieces}. One limit works for all norms since the inequalities
before extraction were simultaneous and \eqref{eq:lsc} applies to any norm on the already
selected subsequence. These inequalities compare expected costs.
\end{proof}

\paragraph{Attainment.}
Minimize $C(g)$ first allowing crossings at fixed intensity. The infimum is finite by
Section~\ref{sec:augment}. A minimizing sequence has bounded $C_2$ because $g(v)\ge m_g|v|$.
Section~\ref{sec:tight} gives an admissible limit attaining the infimum. Apply the proposition to
obtain a noncrossing minimizer since a further decrease would contradict minimality. Take the
Euclidean norm for $C_2$ and $\E X$, and $\ell^1$ for $\E H$ by \eqref{eq:hits}. For $\ell^1$
swaps can tie, but Euclidean cost provides strict termination. This establishes attainment in
Theorem~\ref{th:stationary}. The argument extends to every convex observation body in
Lemma~\ref{lem:hits}.

\paragraph{Ties.}
The unrestricted class also contains a minimizer of $(C(g),C_2)$ in lexicographic order. Among
primary minimizers take a sequence minimizing $C_2$. The common bound $C_2\le C(g)/m_g$ gives a
limit by Section~\ref{sec:tight}. Feasibility and lower semicontinuity force the primary minimum
to persist, and the same argument gives the secondary minimum.

Every such lexicographic minimizer is noncrossing. Otherwise for some integer $b\ge1$ a crossing
with all four endpoints in $[-b,b]^2$ has positive probability. In a uniformly and independently
offset tiling by squares of side $4b$, this box lies strictly inside the tile at zero with
probability $1/4$. In every tile containing an internal crossing choose one by coordinate order
and exchange the blue partners. The swaps are disjoint and stationary, preserve all used
endpoints and may initially create other crossings. As in Section~\ref{sec:uncross}, the tile
costs weakly decrease for $g$ and strictly decrease for Euclidean length on tiles with a swap.
Spreading the old and new selected costs over their tiles gives a nonnegative expected decrease
for $C(g)$ and a strictly positive one for $C_2$ because the tile at zero has positive
probability of a swap. This contradicts the lexicographic minimum.

For example, pair reds $(0,0),(1,3)$ in order with blues $(6,8),(8,5)$. The segments cross, but
both assignments have Manhattan cost $23$. The equality persists under small perturbations since
both blues are strictly above and to the right of both reds. Euclidean cost decreases from
$10+\sqrt{53}$ to $\sqrt{89}+\sqrt{50}$. This explains the need for a tie rule when constructing
a noncrossing optimizer for square hits.

\subsection{Dependence of the distance tail on the construction}\label{sec:tails}

Even a red-covering, stationary, noncrossing matching with the right \emph{order of mean
distance} can have infinite second moment at every fixed $0<\delta\le1$.

Start with the matching of Proposition~\ref{prop:surplus} and independently rotate the whole
configuration by either zero or $\pi/2$ with equal probabilities. Independently sample $T=2^j$
with probability $3/4^{j+1}$ for $j=0,1,\ldots$. Apply $\operatorname{diag}(T,1/T)$ to the
rotated inputs and edges. Conditional on the map, its unit determinant preserves the independent
Poisson inputs. Pullback of translations proves stationarity, and the map preserves
straight-segment disjointness and coverage. The matched-red displacement measure is the
pushforward of the old one conditional on the map, by the area factorization in
Section~\ref{sec:model}.

Write $X'$ for the new typical length. The operator norm is $T$, so
$\E X'\le(\E T)\E X=\tfrac32\E X$. The blue void probability gives $\Prob(X>1)\ge e^{-2\pi}$. On
that event at least one of the two rotations gives $|v_1|>1/2$. For $z\in[2^j,2^{j+1})$ the
strict tail $\Prob(T>z)=4^{-(j+1)}\ge1/(4z^2)$. Independence gives, for $t\ge1$,
\[
\Prob(X'>t)\ \ge\ \tfrac12 e^{-2\pi}\,\Prob(T>2t)
\ \ge\ \frac{e^{-2\pi}}{32t^2}.
\]

There is a corresponding example arbitrarily close in \emph{additive} cost at a fixed
$0<\delta\le10^{-3}$. Start from a Euclidean noncrossing minimizer of cost
$I=I_{|\cdot|}(\delta,0)$, and mix it with its randomly stretched version with probability $q>0$.
The mean is at most $I+qI/2$, while the polynomial lower bound retains the positive factor $q$.
Taking $q$ sufficiently small gives any prescribed positive additive tolerance. The example uses
auxiliary randomness allowed by the model. Thus a small additive tolerance at fixed surplus
cannot guarantee the tail of Proposition~\ref{prop:surplus}.

\section{Uniform additive comparisons with balanced matching}\label{sec:comparison}

\subsection{Square and torus at unit density}\label{sec:poissonize}

\begin{proof}[Completion of the proof of Theorem~\ref{th:stationary}]
The anchored zero-boundary class is contained in the anchored periodic Lipschitz class, which is
contained in the free anchored class. A zero-boundary function extends periodically by pasting
copies. Subdivision along line segments gives the global norm Lipschitz bound and taking the
distance-minimizing lift gives the periodic one. The second inclusion follows from
$d_{\mathrm{per}}(x,y)\le g(x-y)$. Formula \eqref{eq:injection} for equal counts identifies the
periodic and free suprema with the corresponding matching costs for the fixed samples.

For each colour take an infinite list of independent uniform points and an independent Poisson
variable $Z$ of mean $s^2$, with the two constructions independent. Use the first $n_s$ points
for the fixed sample and the first $Z$ for the Poisson sample. Each expected count difference in
absolute value is at most $s+1$ by the variance and rounding. Each anchored supremum changes by
at most $\sqrt2 c_gs$ times the sum of absolute count differences. Dividing by area, the error in
expectation is at most $4\sqrt2 c_g$ for $s\ge1$. Consequently
\begin{equation}\label{eq:torus}
 D_g(s)-6c_g\le T_g(s)\le B_g(s)\le F_g(s)+6c_g.
\end{equation}
By \eqref{eq:auxcost} with $x=s$, the stationary cost also lies in the interval in
\eqref{eq:torus}. By \eqref{eq:boundary} this interval has length at most $(94+12)c_g=106c_g$.
This proves \eqref{eq:stationary}. The ratios follow from \eqref{eq:order} since the lower bounds
diverge. Attainment and the three order estimates were proved in Section~\ref{sec:cost}.
\end{proof}

The effective side in a finite sample need not divide the side of the sample square. We will use
the following estimate to handle this rounding.

\begin{lemma}[Nearby sides]\label{lem:nearby}
For $1\le r\le t\le2r$,
\begin{equation}\label{eq:nearby}
 F_g(r)-95c_g\le F_g(t)\le F_g(r)+99c_g .
\end{equation}
\end{lemma}

\begin{proof}
First $F_g(2r)\le F_g(r)+4c_g$ by dividing into four side-$r$ squares. Each local test anchored
at its corner gives at most its anchored supremum. The subtracted corner values contribute at
most $2\sqrt2 c_gr$ times the sum of the four absolute count differences, each of expectation at
most $\sqrt2 r$. Divide by $4r^2$. The function $x\mapsto I_g(0,1/x)$ is nondecreasing on
$[1,\infty)$ by independent thinning from higher matched intensity to lower. By
Section~\ref{sec:augment} and \eqref{eq:boundary},
\[
 F_g(x)-95c_g\le D_g(x)-c_g\le I_g(0,1/x)\le F_g(x).
\]
Monotonicity at $r,t,2r$ now gives \eqref{eq:nearby}.
\end{proof}

\subsection{A deterministic inequality for finite lists}\label{sec:tree}

The next inequality charges the cost above the base scale to positive count imbalances. It avoids
any independence assumption between the cells at different locations or different scales.

\begin{lemma}[Hierarchical estimate]\label{lem:tree}
Partition a square of side $2^j s$ into dyadic cells down to side $s$. For $L=R-B$ on this square
with $L(Q_{2^js})\le0$, write $A_C(L)$ for the free anchored supremum restricted to a cell $C$,
anchored at its lower left corner. Then the minimum cost of covering every red obeys
\begin{equation}\label{eq:hierarchy}
 \operatorname{cost}\le
 \sum_{C:\,\mathrm{side}=s} A_C(L)
 +2\sqrt2 c_g\sum_{i=0}^{j-1}h_i
      \sum_{C:\,\mathrm{side}=h_i} L(C)_+,\qquad h_i=2^i s .
\end{equation}
\end{lemma}

\begin{proof}
For any nonnegative test in \eqref{eq:injection} let $a_C$ be its corner value on base cells and
its minimum over $\overline C$ on larger cells. Telescoping along the tree gives
\[
\begin{aligned}
 \int f\,dL
 &=\sum_{C:\,\mathrm{side}=s}\int_C(f-a_C)\,dL
   +a_{\mathrm{root}}L(\mathrm{root})\\
 &\quad+\sum_{C\ne\mathrm{root}}
    (a_C-a_{\mathrm{parent}(C)})L(C).
\end{aligned}
\]

The base integrals are bounded by $A_C(L)$ and the root term is nonpositive, including when
$j=0$. Each difference in the second sum lies between zero and the parent diameter in $g$. This
proves \eqref{eq:hierarchy}. The positive parts on the right involve only counts, regardless of
spatial dependencies between cells.
\end{proof}

\subsection{Excess supply and prescribed omissions}\label{sec:samples}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
Use $P,S,R_*$ as in Theorem~\ref{th:finite}. Dilate to $Q_S$ of area $N$. The expected optimal
cost after dilation, divided by area, is $\E\mathcal T_g/\sqrt N$. Put
$j=\lfloor\log_2(S/R_*)\rfloor\ge0$ and $s=S/2^j\in[R_*,2R_*)$. Then $Ps/N\le3$. This is
immediate at $P=0$, follows from $s<2R_*\le2N/P$ for $0<P\le N$, and follows from $s<2$,
$P\le3N/2$ for $P>N$.

Partition into $4^j$ base squares of side $s$. For either $m=M$ or $m=P$, consider $N$ reds and
$N+m$ blues in the dilated square. In a base square the counts are independent binomials of means
$s^2,(1+m/N)s^2$ and variances bounded by their means. Conditional on the counts the local lists
are independent uniform. Couple these to two unit Poisson lists on that square by common infinite
uniform lists and independent Poisson counts. The expected sum of absolute count differences is
at most
\[
 s+s+\sqrt{5/2}\,s+s+(m/N)s^2\le(6+\sqrt{5/2})s,
\]
by bounding each deviation by its standard deviation and using $ms/N\le3$. Thus any anchored
Lipschitz supremum, free or zero-boundary, changes in expectation by at most $11c_gs^2$, by the
amplitude bound $\sqrt2 c_gs$. This is a marginal estimate on each cell and requires no
independence between cells.

\paragraph{Lower bound.}
Take $m=M$ and paste zero-boundary maximizing tests for the actual local differences. They give a
globally $g$-Lipschitz function of amplitude at most $c_gs/2$. Against the total difference its
value is bounded by the cost of any admissible matching plus $(c_gs/2)(M+2k)$ for the $k$ unused
reds and $M+k$ unused blues. The inequality is pathwise for measurable supremum values. Sum the
marginal comparison, divide by $N$ and use $M+2k\le2P$ to obtain
\[
 \E\mathcal T_g/\sqrt N\ge D_g(s)-14c_g .
\]

\paragraph{Upper bound.}
Append $k$ independent temporary uniform blues, so $m=P$. A covering injection leaves at least
$N-k$ pairs when temporary blues are removed. Discard excess pairs and uncross as in
Section~\ref{sec:grid}. Starting at an optimum of the original problem and applying the same
swaps proves equality with the noncrossing optimum.

Apply \eqref{eq:hierarchy} to the augmented inputs. The expected base contribution is at most
$N(F_g(s)+11c_g)$. For $j>0$, we have $R_*<S$, $P>0$ and $s\ge N/P$. At side $h=2^is$, the signed
count $Z$ of one cell has mean $-Pp$ and variance at most $(2N+P)p\le4Np$, where $p=h^2/N$. As in
Section~\ref{sec:augment}, $\E Z_+\le N/P$. There are $N/h^2$ cells at the level. The expected
extra cost is at most
\[
 2\sqrt2 c_g\sum_{i=0}^{j-1}\frac{N^2}{P\,2^is}
 \le4\sqrt2 c_g\,\frac{N^2}{Ps}\le4\sqrt2 c_g N .
\]
For $j=0$ the sum is empty even for $P=0$. Since $11+4\sqrt2<17$, this gives
\begin{equation}\label{eq:bracket}
 D_g(s)-14c_g\le\E\mathcal T_g/\sqrt N\le F_g(s)+17c_g.
\end{equation}

\paragraph{Comparison at the effective side.}
By \eqref{eq:boundary} this interval lies in $[F_g(s)-108c_g,F_g(s)+17c_g]$. By \eqref{eq:torus}
either balanced cost at $R_*$ lies in $[F_g(R_*)-100c_g,F_g(R_*)+6c_g]$. Apply \eqref{eq:nearby}
with $r=R_*$ and $t=s$. Each absolute difference in \eqref{eq:finite} is bounded by
\[
 c_g\max\{99+17+100,\ 95+108+6\}=216c_g .
\]
This proves the comparison, and by \eqref{eq:order} the order and ratio statements for large $R_*$.

For bounded $R_*$ the upper bound follows from \eqref{eq:order}. For a specified red the
probability of any blue within Euclidean distance $1/(8\sqrt N)$ in the original square is at
most $(N+M)\pi/(64N)\le\pi/32$. At least $N/2$ reds must be matched. Subtract the expected count
of reds with any such close blue to see that every rule has expected total cost at least
$m_g(1/2-\pi/32)\sqrt N/8$. This covers the remaining range, including $N=1$.
\end{proof}

\paragraph{Direct comparison with the stationary problem.}
With $s$ as in the proof of Theorem~\ref{th:finite}, if $\sqrt N\le P\le N$, then $R_*=N/P$ and
$1\le Ps/N<2$. Thus \eqref{eq:auxcost} with $x=s$, $\delta=M/N$ and $u=k/N$ puts the stationary
cost in $[D_g(s)-2c_g,F_g(s)+6c_g]$, since $y+3/y\le4$ for $1\le y\le2$. From \eqref{eq:boundary}
and \eqref{eq:bracket},
\[
 \left|\E\mathcal T_g/\sqrt N-I_g(M/N,k/N)\right|\le114 c_g .
\]

\subsection{Conditional Euclidean normalization}\label{sec:normalization}

For clarity, we state the extra asymptotic needed to express the leading constant. In the
Euclidean metric on the unit flat torus, let $W_1^{\mathrm{per}}$ be the minimum \emph{average}
distance for two independent samples of size $n$. Suppose that
\begin{equation}\label{eq:hypothesis}
 \lim_{n\to\infty}\sqrt{\frac{2\pi n}{\log n}}\,\E W_1^{\mathrm{per}}=\kappa_1 .
\end{equation}
Then
\begin{equation}\label{eq:constant}
 \lim_{\delta+u\downarrow0}\frac{I_{|\cdot|}(\delta,u)}{\sqrt{\log(1/(\delta+u))}}
 =\frac{\kappa_1}{\sqrt\pi}.
\end{equation}

Indeed $T_{|\cdot|}(s)=(n_s/s)\E W_1^{\mathrm{per}}$ at sample size $n_s$, $\sqrt{n_s}/s\to1$ and
$\log n_s/\log s\to2$. Use \eqref{eq:stationary} divided by $\sqrt{\log s}$ as $s\to\infty$.
Division by $1-u\to1$ gives the same limit for minimum conditional mean.

The hypothesis \eqref{eq:hypothesis} is the $q=1$ assertion in Armegioiu, Goldman, Grotto and
Trevisan \cite[Theorem 1.1]{aggt}. Our comparisons use no leading-constant assumption. Under
\eqref{eq:hypothesis}, the same scaling and \eqref{eq:finite} give
\[
  \frac{\E\mathcal T_{|\cdot|}}{\sqrt{N\log R_*}}
   \longrightarrow \frac{\kappa_1}{\sqrt\pi}
   \qquad\text{whenever } R_*\longrightarrow\infty .
\]
Norm equivalence alone does not determine the constant for the square-hit objective, which
involves $\ell^1$.

\section{A finite optimization for Peres's question}\label{sec:peres}

Noncrossing alone allows strict local improvements. For example, take two oppositely directed
parallel segments of length $100$ at separation one, with their opposite endpoints aligned.
Exchanging partners costs two in total. Small perturbations preserve both disjointness and the
strict saving. Theorem~\ref{th:escape} thus leaves open whether every near-full noncrossing
sequence must lose all bounded displacements. We finish by expressing this alternative through an
optimization on finite squares.

\begin{proposition}[Finite-square criterion]\label{prop:criterion}
A stationary noncrossing perfect matching of two independent unit Poisson processes in the plane
exists exactly when for some $\rho>0$ and sides $s\to\infty$ there are noncrossing partial
matchings inside $Q_s$ of independent unit restrictions with expected unmatched red count
$o(s^2)$ and positive upper limit of the expected fraction of centres in $Q_s$ whose closed
$\rho$-disk misses the drawing.
\end{proposition}

\begin{proof}
For necessity, retain only the edges of a plane solution with both endpoints in the square. The
expected number of lost reds divided by area is
\[
 \int [1-(1-|v_1|/s)_+(1-|v_2|/s)_+]\,\nu(dv)\to0
\]
by overlap area and dominated convergence. Restriction only deletes edges and a disk is missed
with positive probability for some radius by Theorem~\ref{th:recovery}. For sufficiency use
independent copies in a tiling with uniform independent offset modulo $s$. Offset averaging
divides each expected count by $s^2$, and the proportion of centres lost to the boundary layer is
at most $4\rho/s$. Theorem~\ref{th:recovery} applies.
\end{proof}

The reward for an empty disk can be combined with a penalty for leaving red points unused. In the
following formulation we count only disks in the interior so that a reward in a block is
preserved when the block is incorporated into a larger square.

For fixed $\rho,t>0$ and integer $s\ge1$, let $A_s(M,\rho)$ be the area of centres whose closed
radius-$\rho$ disk lies inside the interior of $Q_s$ and misses the drawing. Define
\[
 Z_s(\rho,t)=s^{-2}\max_M(A_s(M,\rho)-tU_s(M))
\]
over noncrossing partial matchings on the two independent unit Poisson restrictions, where $U_s$
is the unused red count.

The maximum is measurable, since there are finitely many choices and each area is an integral of
measurable distance inequalities. Coordinate order selects a maximizer.

\begin{proposition}[Ordered limit of the finite scores]\label{prop:score}
For every $\rho,t>0$ the limit
\[
 \Phi(\rho,t)=\lim_{s\to\infty}\E Z_s(\rho,t)=\sup_{s\ge1}\E Z_s(\rho,t)
\]
exists in $[0,1]$ along integer sides and $Z_s(\rho,t)\to\Phi(\rho,t)$ in $L^1$. Moreover,
\[
 \lim_{\rho\downarrow0}\lim_{t\to\infty}\Phi(\rho,t)
 =
 \begin{cases}
  1 & \text{if a stationary noncrossing perfect matching exists},\\
  0 & \text{otherwise}.
 \end{cases}
\]
\end{proposition}

\begin{proof}
Indeed $-tR(Q_s)/s^2\le Z_s\le1$. For fixed integer $b$ use independent optimizing rules in $m^2$
disjoint $b$-squares with $m=\lfloor s/b\rfloor$, leaving the remainder unused. All their
rewarded disks still qualify. Thus
\[
 Z_s\ge (b^2/s^2)\sum_{i=1}^{m^2}Z_b^{(i)}-tR(\mathrm{remainder})/s^2 .
\]
The last term vanishes in $L^1$ since the remaining area is at most $2bs$, and the sum with
prefactor tends in $L^1$ to $\E Z_b$ by independence, finite variance and $mb/s\to1$. This gives
$\liminf_s\E Z_s\ge\E Z_b$ for every $b$, proving convergence to the supremum. The noncrossing
maximum-cardinality Euclidean minimizer has expected unused red count at most $s/\sqrt2$ by
symmetry and variance, so $\Phi\ge0$. The displayed bound also gives
$\limsup_s\E(\Phi-Z_s)_+\le\Phi-\E Z_b$ by the 1-Lipschitz positive-part map. Take the supremum
of the block means and then use convergence of the means to get $L^1$ convergence.

Both outer limits exist by monotonicity. If the limit as $t\to\infty$ is positive at some $\rho$,
choose $t_j,s_j\to\infty$ with expected scores bounded below by $c>0$, using convergence for each
fixed $t_j$. Expected normalized area is at least $c$ and expected unused fraction at most
$1/t_j$, so Proposition~\ref{prop:criterion} applies. Conversely restriction of a plane solution
gives $\Phi(\rho,t)\ge\Prob(N_\rho=0)$ for every fixed $t$, since the penalty vanishes in
expectation per area and interior centres have fraction $(1-2\rho/s)_+^2$. The closed trace
misses zero almost surely by \eqref{eq:area} applied to the constant solution. Hence the lower
bound tends to one as $\rho\downarrow0$.
\end{proof}

The order of limits matters. At fixed $s$ the red excess has positive probability of being
strictly positive, so $\E Z_s(\rho,t)\to-\infty$ as $t\to\infty$. The value of the ordered limit
in Proposition~\ref{prop:score} remains open.

\appendix

\section{Finite-scale estimates for disk observations}\label{sec:quant}

The compactness argument proves \eqref{eq:disk} without a rate. Here we give two uniform
estimates connecting bounded displacements to the probability of observing only a few edges. The
first uses two short edges at different angles to find a region free of long edges. The second
uses the Poisson density of the red points in long thin rectangles.

\subsection{An angular estimate}\label{sec:angular}

\begin{lemma}[Two long segments]\label{lem:angle}
For $L,\rho>0$ and any measurably enumerated stationary countable family of segments or rays with
no transverse crossings in their relative interiors, the probability of two members of length at
least $L$ meeting $B_\rho$ with absolute directional determinant at least $\epsilon$, where
$0<\epsilon\le1$, is at most
\begin{equation}\label{eq:angle}
 512\lceil32\pi/\epsilon\rceil\,\rho/(\epsilon L).
\end{equation}
\end{lemma}

\begin{proof}
Choose on each witness a point in the disk and a direction giving at least $L/2$ of forward
travel. One may take the closest point to the centre and the longer side, breaking ties by a
fixed coordinate order. Split the event by the arc of the first direction $u$ in an equal
partition of the circle into $\lceil32\pi/\epsilon\rceil$ arcs and by
$\sigma=\operatorname{sign}\det(u,-v)$ for the second direction $v$. Use existence of such a
witness pair for each class. Rotate the midpoint direction of the arc by $\sigma\epsilon/4$ to
get $w$.

Two occurrences of that class at $0,tw$ with $64\rho/\epsilon\le t\le L/4$ are impossible. Take
$u$ at the first and $v$ at the second, and set $z=-v$. The two first directions differ by at
most $\epsilon/16$, so $\det(u,z)$ has sign $\sigma$ and magnitude at least $15\epsilon/16$. In
$w=\alpha u+\beta z$,
\[
 \begin{aligned}
 \beta&=\det(u,w)/\det(u,z)\in(0,1/3],\\
 \alpha&=w\cdot u-\beta z\cdot u\in[\cos(5/16)-1/3,4/3]\subset(1/2,4/3].
 \end{aligned}
\]
Indeed the signed angle to $w$ has sign $\sigma$ and magnitude between $3\epsilon/16$ and
$5\epsilon/16$, giving $|\det(u,w)|>\epsilon/10$. The difference of the chosen starting points is
$tw+h$ with $|h|\le2\rho$. Each coefficient changes by at most $2\rho/(15\epsilon/16)\le t/30$,
and the second stays positive since $t|\det(u,w)|>2\rho$. Both coefficients lie strictly between
zero and $2t\le L/2$. This gives an interior transverse crossing. Thus translates of one class by
$j(64\rho/\epsilon)w$ for $0\le j\le\lfloor L\epsilon/(256\rho)\rfloor$ are disjoint up to null
sets. Sum their equal-probability bounds over the arcs and signs to obtain \eqref{eq:angle}.
\end{proof}

\subsection{From short edges to an empty disk}\label{sec:witness}

\begin{proposition}[Two short edges]\label{prop:witness}
Given $A,\eta>0$, there exist $R_0,a_0,c>0$ depending only on $A,\eta$ such that every stationary
noncrossing matching in our model with $\nu(B_A)\ge\eta$ satisfies
\[
  \E V_{R_0}\ge c,\qquad \Prob(N_{a_0}=0)\ge c .
\]
\end{proposition}

\begin{proof}
Choose $R_0$ with $\pi R_0^2\eta\ge3$. The count $Z$ of red endpoints of pairs of length at most
$A$ in $B_{R_0}$ has mean at least three and second moment at most $m^2+m$ with $m=\pi R_0^2$.
Since $\E[Z\ind_{\{Z\ge2\}}]\ge2$, Cauchy--Schwarz gives $\Prob(Z\ge2)\ge p=4/(m^2+m)$. Choose
deterministic $0<h\le1$ so that with probability greater than $1-p/4$ every two disjoint pairs of
input points in $B_{R_0+A}$ have absolute directional determinant at least $h$, and every
candidate midpoint has distance at least $h$ from \emph{all} input points, including its
endpoints. Only points in $B_{R_0+A+1}$ need to be tested. Almost surely there are finitely many
candidates, and general position makes each relevant distance and determinant positive. The
inputs can be dominated by a common pair of independent processes of intensities $1,2$ by adding
blue points. Choose $h$ for this dominating pair. With probability at least $3p/4$ two witness
edges satisfy these conditions, giving $\E V_{R_0}\ge3ph/4$ uniformly over the laws under
consideration.

\paragraph{Excluding long segments.}
Set $S_0=R_0+A+2$, $r=h^2/32$. Choose $L>A$ with \eqref{eq:angle} at $(\rho,\epsilon)=(S_0,h/4)$
below $p/4$. With probability at least $p/2$ the two witnesses exist and every two long edges
(length at least $L$) meeting $B_{S_0}$ have determinant in absolute value below $h/4$. Suppose a
long edge of direction $w$ hits $B_r(m_0)$ about a witness midpoint at $x$. Its endpoints have
distance at least $h-r$ from $x$. For the witness direction $u$, if $|\det(u,w)|\ge h/4$, solving
$m_0+su=x+tw$ gives $|s|,|t|\le4r/h=h/8$. The witness half-length is at least $h$, so this is a
forbidden interior crossing. Hence that determinant is below $h/4$. For unit directions $a,b,c$,
expansion in $(b,b^\perp)$ gives
\[
 |\det(a,c)|\le|\det(a,b)|+|\det(b,c)|.
\]
If both midpoint disks were hit, using the two long directions in this inequality twice gives
determinant below $3h/4$ between witnesses. The same argument includes one long edge hitting both
disks. Therefore some midpoint disk meets no long edge.

\paragraph{Removing the short segments.}
This disk still contains its witness. Choose an integer $K\ge1$ with
$\Prob(R(B_{S_0+L})>K)<p/4$.
Every remaining segment meeting the disk has its red endpoint in this deterministic enlarged
ball. Thus with probability at least $p/4$ a disk $B_r(m_0)\subset B_{S_0}$ meets at most $K$
segments in total. Fix
\[
 a_0=\min\{r/8,\ \pi r/(32K)\}>0 .
\]
In the open concentric disk of radius $r/2$, the closed $a_0$-neighbourhood of any supporting
line occupies area at most $2a_0r$, by integrating chords parallel to the line. The union of
these tubes occupies at most $2Ka_0r\le\pi r^2/16$. The remaining area is at least $3\pi r^2/16$.
Each remaining centre has a closed radius-$a_0$ disk contained in $B_r(m_0)$ and disjoint from
all meeting segments, including the witness. No other segment can enter it. Integrate the
indicator of a missed closed disk over all centres in $B_{S_0}$. By Tonelli and stationarity,
\[
 \pi S_0^2\,\Prob(N_{a_0}=0)
 \ \ge\ (p/4)\,3\pi r^2/16 .
\]

Taking the smaller of the two lower bounds proves the assertion. The integration over centres
avoids a measurable selection of an empty disk.
\end{proof}

\subsection{An upper bound on the probability of few hits}\label{sec:few}

\begin{proposition}[Few hits in a fixed disk]\label{prop:few}
For a stationary noncrossing partial matching with unit Poisson red input put
$q_L=1-\nu(\{|v|\ge L\})$. This is the intensity of unmatched reds and reds with length below
$L$. If $0<\rho\le\ell\le T$, $L\ge4T$, $\epsilon=\rho/(16T)$ and $k$ is a nonnegative integer,
then
\begin{equation}\label{eq:few}
 \begin{aligned}
 \Prob(N_\rho\le k)
 &\le64q_L+\frac{2(\ell+64k/\rho)}{\pi T}\\
 &\quad+512\lceil32\pi/\epsilon\rceil\frac{2T}{\epsilon L}
       +10^7(T/\rho)^3 e^{-\ell\rho/64}.
 \end{aligned}
\end{equation}

For fixed $\rho$ this is at most $64q_L+C_\rho(1+k+\log L)L^{-1/4}$ for large $L$, by $T=L^{1/4}$
and $\ell=\rho+(320/\rho)\log(T/\rho)$.
\end{proposition}

\begin{proof}
By \eqref{eq:angle}, except with probability at most the third term, all long edges meeting
$B_{2T}$ have $|w\cdot e|\le\epsilon$ for a common perpendicular $e$ to a direction $d$ chosen
from one such edge, using a default if none exist.

Require every open rectangle of dimensions $\ell$ by $\rho/2$ centred in $B_T$ in any orientation
to contain at least $\ell\rho/16$ red points. Test rectangles of dimensions $\ell/2$ by $\rho/4$
at lattice centres of mesh $\rho/32$ in $[-3T,3T]^2$ in $\lceil64\pi T/\rho\rceil$ equally spaced
directions. Rounding moves the centre at most $\rho/32$ and changes the angle by at most
$\rho/(32T)$. The smaller rectangle has radius at most $T$, so the total displacement is at most
$\rho/16$, less than either margin. Every desired rectangle thus contains a test rectangle. There
are at most $(193T/\rho)^2(203T/\rho)\le10^7(T/\rho)^3$ tests. Each count has mean
$\mu=\ell\rho/8$ and probability at most $e^{-\mu/8}$ of falling below $\mu/2$, by applying
Markov's inequality to $2^{-\mathrm{count}}$. This proves the last error bound uniformly over the
possibly data-dependent direction.

On both good events let $A$ consist of centres in $B_T$ whose disks meet at most $k$ edges. At
height $t$ in direction $e$ take two centres in $A$ separated along $d$ by $a\ge\ell$. The open
rectangle between their longitudinal coordinates and at heights within $\rho/4$ of $t$ lies in
$B_{2T}$ and contains $\lfloor a/\ell\rfloor$ disjoint open testable rectangles of length $\ell$
centred on the joining segment. It has at least $a\rho/32$ reds. Each long red edge from there
reaches the longitudinal coordinate of the centre ahead of it within $2a\le4T\le L$ since
$|w\cdot d|\ge1/2$. Its height changes by at most $4T\epsilon=\rho/4$, so it hits the
corresponding disk. There are at most $2k$ such reds.

Let $S_t$ count the other type of reds, those contributing to $q_L$, in $B_{2T}$ with height
within $\rho/4$ of $t$, and let $S'$ count that type in $B_{2T}$. Then $a\rho/32\le2k+S_t$. The
slice length of $A$ is at most $\ell+64k/\rho+32S_t/\rho$ by bounding all pairwise distances.
Since $\int S_t\,dt=(\rho/2)S'$ in every orientation, we have
\[
 |A|\le2T(\ell+64k/\rho)+16S'.
\]
Use the trivial bound $\pi T^2$ on the failure events. Stationarity gives $\E S'=4\pi T^2 q_L$
and $\E|A|=\pi T^2\Prob(N_\rho\le k)$, proving \eqref{eq:few}.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}